\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.12in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Finitely dependent nets in every dimension},pdfauthor={David Ganz},
  pdfsubject={Point processes, random nets and the dependence range for narrow gaps}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\1}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\allowdisplaybreaks[2]
\begin{document}
\title{Finitely dependent nets in every dimension}
\author{David Ganz}
\thanks{ORCID: 0009-0007-5800-6981.}
\begin{abstract}
In every finite-dimensional normed space and at every scale $m>0$, we construct an isometry-invariant random set whose points have mutual distances greater than $m$ and whose closed $m$-balls cover the space. Its restrictions to arbitrary Borel sets farther than $C_d m$ apart are independent, uniformly over the norm in dimension $d$. This answers questions of Holroyd and of Chandgotia and Thorat on the line. We obtain range $O(D^3 m)$ on complete $D$-doubling spaces, conditional absolute continuity in bounded windows, and nested random partitions with finite dependence at each scale.

For stationary point processes on the line with gaps in $(a,b)$, where $0<a<b$, the infimum dependence range has order $ab/(b-a)$. As $b/a$ decreases to one, the ratio to this scale converges to a circle-valued variational minimum in $(1.00025,17]$. At prescribed intensity $\lambda$ in $(1/b,1/a)$ the correct scale is the reciprocal of the distance from $\lambda$ to the nearer endpoint. We identify a limiting profile with relative error tending to zero uniformly over these intensities. The results also hold with reflection symmetry imposed. We give quantitative bounds on the asymptotic count variance and prove a central limit theorem.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{The questions and the bounds}

Can one cover the plane by closed unit disks whose centers are more than one unit apart, in a way that looks the same in all directions and gives exact independence at large distances? A randomly shifted lattice can meet geometric constraints while still revealing its shift from far away. A homogeneous Poisson process gives independence on disjoint sets but leaves arbitrarily large holes. We give a construction starting from isolated Poisson points at a vanishing scale.

In a metric space $X$, an \emph{$m$-net} is a subset $P$ such that
\[
 x,y\in P,\ x\ne y \ \Longrightarrow\ d(x,y)>m,
 \qquad
 X=\bigcup_{x\in P}\overline B(x,m).
\]
We regard locally finite sets as simple counting measures. A process is \emph{$R$-dependent} if for every two Borel sets $A,B$ with $\dist(A,B)>R$, the entire restrictions to $A$ and $B$ are independent. Thus interlaced sets are allowed. We call $R$ a dependence range. All isometries in invariance statements are surjective. We say that $X$ is $D$-doubling if each closed ball of positive radius can be covered by at most $D$ closed balls of half the radius.

\begin{theorem}\label{net}
Let $m>0$. In $\R^d$ with any norm, $d\ge1$, there is an isometry-invariant random $m$-net of dependence range at most
\[
 380\,\lceil (17/2)^d\rceil\,m .
\]
In every nonempty complete $D$-doubling metric space there is an isometry-invariant random $m$-net of dependence range at most $380\max(2,\lfloor D\rfloor^3)m$.
\end{theorem}

On $\R$, an $m$-net is precisely a set unbounded in both directions whose consecutive gaps lie in $(m,2m]$. Theorem~\ref{net} answers Question~9.4 of Chandgotia and Thorat \cite{CT}, who heard the question from Yinon Spinka. It also answers the point-process question suggested by Ken Alexander in Holroyd \cite[Question~(4)]{Hol}. That question asks for stationarity, positive lower and finite upper gap bounds, and independence across a sufficiently long intervening interval. The independence requested there follows by taking the two half-lines farther apart than the range in the theorem.

How much dependence is needed if the gaps are required to be almost constant? For $0<a<b<\infty$ let $R_*(a,b)$ be the infimum of dependence ranges of stationary simple point processes on $\R$, almost surely unbounded in both directions with all consecutive gaps in $(a,b)$. Let $R_{\sym}(a,b)$ be the corresponding infimum when reflection invariance is also required. Write
\[
 \delta=\frac1a-\frac1b,\qquad \omega=\frac12\left(\frac1a+\frac1b\right),
 \qquad c=1.00025 .
\]

\begin{theorem}\label{range}
There are absolute constants $\rho,\rho_{\sym}$ with
$ c<\rho\le\rho_{\sym}\le17 $ such that
\begin{align}
 \max\left\{a\left\lceil\frac{a}{b-a}\right\rceil,\frac{c}{\delta}-2b\right\}
 &\le R_*(a,b)\le R_{\sym}(a,b)\le\frac{\rho_{\sym}}{\delta},
 \label{bounds}\\
 \lim_{b/a\downarrow1}\delta R_*(a,b)&=\rho,\qquad
 \lim_{b/a\downarrow1}\delta R_{\sym}(a,b)=\rho_{\sym}.\label{limit}
\end{align}
In fact $\delta R_*(a,b)\le\rho$ at every ratio. Both constants are minima over laws of circle-valued paths, as specified in Definition~\ref{phasedef}.
\end{theorem}

The first lower bound in \eqref{bounds} is at least $1/(2\delta)$, since $\lceil u\rceil\ge (1+u)/2$ for $u>0$. Thus the order $ab/(b-a)$ holds over the whole parameter range. For instance, for gaps in $(1,1+\varepsilon)$ the optimal range is asymptotic to $\rho/\varepsilon$ without reflection symmetry. The lower bound $c>1$ distinguishes the limit from the value suggested by the last forbidden interval of pair distances, or by the compact support of the covariance alone.

\subsection*{Prescribing the intensity}
For the same class of processes write $R_*(a,b;\lambda)$ and $R_{\sym}(a,b;\lambda)$ when the expected number of points per unit length is prescribed to be $\lambda$. The feasible intensities form the open interval $(1/b,1/a)$. Put
\begin{equation}\label{param}
 p=\frac{\lambda-1/b}{\delta},\qquad
 \epsilon=\min\left\{\lambda-\frac1b,\frac1a-\lambda\right\}
         =\delta\min\{p,1-p\}.
\end{equation}
Here $p$ is the relative position of $\lambda$ in the interval of rates. The distinction between $\delta$ and $\epsilon$ matters even with $a,b$ fixed. For instance, if the gaps lie in $(1,2)$ and $\lambda$ increases to one, the points must look increasingly like a translate of the integers on short windows. The dependence range has to diverge.

\begin{theorem}\label{profileintro}
For $0<a<b$ and $1/b<\lambda<1/a$,
\[
 \frac{1}{12\epsilon}\le R_*(a,b;\lambda)
 \le R_{\sym}(a,b;\lambda)\le\frac{17}{2\epsilon}.
\]
There are continuous functions $K_*,K_{\sym}$ on $(0,1)$, symmetric about $1/2$, such that for $i\in\{*,\sym\}$,
\begin{equation}\label{uniform}
 \lim_{b/a\downarrow1}\ \sup_{0<p<1}
 \left|\frac{\delta R_i(a,b;1/b+p\delta)}{K_i(p)}-1\right|=0 .
\end{equation}
The functions are minima over the path laws defining $\rho,\rho_{\sym}$ with mean signed angular velocity fixed at $2\pi(p-1/2)$. They satisfy
\[
 \min_p K_*(p)=\rho,\qquad \min_p K_{\sym}(p)=\rho_{\sym}.
\]
For fixed $a,b$, as $\lambda$ approaches either endpoint, $\epsilon R_i(a,b;\lambda)$ converges to the same constant $\Gamma_i$ at the two ends, independent of $a,b$.
\end{theorem}

The theorem does not require the mean velocity of an unconstrained minimizer to be zero. The symmetry of the profile comes from conjugating a path, which changes the sign of its velocity. Averaging two laws of opposite velocities can introduce dependence through the choice of law.

\subsection*{Further results}
Two questions arise naturally from the constructions.
\begin{itemize}
\item Can one impose additional spatial requirements on the net? We give a local extension of any prescribed separated set. For the unprescribed construction the law inside each bounded window, conditional on the full exterior, has a density with respect to a Poisson law. We then organize nets into random nested partitions. At each scale all the finer closed cells together have finite dependence with range proportional to that scale.
\item How much do the counts of a line process fluctuate? We show that if $\delta R$ stays bounded for processes of range $R$ with gaps in $(a,b)$, the variance per unit length is comparable to $1/R$. The proof gives explicit inequalities for each process. For one family with prescribed intensity we compute the variance coefficient in terms of the intensity of an auxiliary net.
\end{itemize}

\subsection*{Method and related work}
Holroyd and Liggett \cite{HL} constructed a stationary $1$-dependent proper four-coloring of the integers. Holroyd, Schramm and Wilson \cite[Corollary~11]{HSW} obtained lattice nets as finitary factors with a fast tail bound on the coding radius, using a color-ordered selection. Chandgotia and Thorat \cite[Theorem~3.3]{CT} give shift-invariant finitely dependent nets on infinite finitely generated groups. Holroyd \cite{Hol} obtained isometry-invariant finitely dependent colorings on integer lattices. Tim\'ar \cite[Theorem~1]{Tim} obtained finitely dependent finitary colorings of bounded-degree graphs using path colorings. We adapt the path decomposition to random proximity graphs, keeping track of which part of the geometry determines a conditional law. We reduce the palette using the polynomial method of Linial \cite{Lin} and the affine updates of Barenboim, Elkin and Goldenberg \cite{BEG}.

The continuum construction needs two further steps. First we thin at geometrically increasing scales. The total distance spent on dependence stays bounded even as the number of scales tends to infinity. The weak limit has bounded holes, but strict separation can be lost. We use the limiting points as centers of a fresh local sampling procedure. The scale ratio is chosen so that both thinning and sampling require only three iterations of a doubling cover.

For the quantitative problem we record position within a gap as an angle and subtract a deterministic rotation. This converts the small spread of reciprocal gaps into a fixed speed bound. In the reverse direction a small slowdown ensures strict gap inequalities. A compactness argument identifies the limiting optimization problem. Finally we combine a near-equality estimate for the classical minimum-curvature bound on correlations with a count of changes in the direction of motion. The latter step uses independence of the endpoint velocities as well as the endpoint values.

For point processes with a given dependence range and intensity, the theory of Shearer's process gives sharp avoidance bounds \cite{HT,HTline}. We use one consequence, the threshold $1/\ee$ for the product of intensity and range on the line, and give a direct proof of the required estimate. Avoidance controls one side of the problem. Even when this product is large, near equality of the two gap bounds forces a long range for another reason. The number of turns in the phase construction is then highly constrained.

The proofs are organized as follows. Sections~\ref{color} and \ref{construction} prove Theorem~\ref{net}. Sections~\ref{completion} and \ref{partitions} give the extensions on metric spaces. Section~\ref{line} identifies the limiting constants in Theorem~\ref{range}. Sections~\ref{rates}--\ref{ends} prove Theorem~\ref{profileintro}. Section~\ref{lower} supplies the numerical lower bound in Theorem~\ref{range}, and Section~\ref{counts} treats the fluctuations.

\section{Coloring conditional on a configuration}\label{color}

We work on proper separable metric spaces, with $B(x,t)$ denoting an open ball. For $A\subset X$ write $A^{+t}=\{x:\dist(x,A)\le t\}$. The restriction sigma field is generated by counts in bounded Borel subsets, with marks included for marked processes. Two elementary rules will be used throughout.
\begin{itemize}
\item If the output in each bounded $A$ is measurable from the input in $A^{+t}$, a dependence range $R$ increases to at most $R+2t$.
\item Conditionally independent marks, each with distribution determined by its own point and its existing marks, preserve the dependence range. Indeed, condition on the input and integrate the two conditional probabilities, each depending only on the corresponding restriction.
\end{itemize}
Both rules extend from bounded to arbitrary Borel sets by exhaustion and the monotone class theorem. For measurability one can enumerate locally finite configurations shell by shell using distance from a fixed origin and a Borel order in each bounded shell. For example, encode points by membership in a countable base and sort the finite list of distinct binary codes lexicographically. Each digit of the ordered list is measurable from the counts in finite intersections of base sets and their complements. The codes recover the points measurably by taking successively smaller base neighborhoods. These enumerations serve only to define kernels whose laws are independent of the enumeration.

\subsection{Local laws and deterministic operations}
The distinction between computing a value and determining its distribution will recur. The following formulation records the quantifiers in a useful order. Suppose $P$ is an input, $Y$ the output of a probability kernel given $P$, and $\mathcal F_A(P)$ the information in the input on $A$. For numbers $u,v\ge0$, suppose that whenever $A$ is bounded and $f$ is bounded measurable on the corresponding output restrictions,
\[
 M_{A,f}(P)=\E[f(Y|_A)\mid P]
 \quad\text{is }\mathcal F_{A^{+u}}(P)\text{-measurable}.
\]
Suppose also that for $\dist(A,B)>v$ one has
\[
 \E[f(Y|_A)g(Y|_B)\mid P]=M_{A,f}(P)M_{B,g}(P).
\]
If $P$ has range $R$, the joint object $(P,Y)$ then has range at most
\begin{equation}\label{kernel}
 \max\{v,R+2u\}.
\end{equation}
Indeed one can multiply the two factors by arbitrary bounded functions of $P|_A$ and $P|_B$ respectively before integrating. The enlarged input restrictions are independent under the indicated distance hypothesis, so the expectation factors for products of input and output tests. The monotone class theorem gives all joint tests. In a deterministic operation with reading radius $u$ the second condition holds for every pair. For a random operation the first condition alone does not suffice. For example, coloring the entire set using one fair coin has local single-window probabilities and can transmit information across an arbitrary distance.

It is also useful that independent processes with ranges at most $H$ have joint range at most $H$, even for a countable family. Test first a product of functions involving only finitely many members. Independence across members gives a product of expectations, each of which factors between the two windows. Cylinder sets generate the full sigma field. Likewise, if every finite prefix of a sequence of jointly constructed processes has the same bound $H$, the entire sequence has that bound. In the latter statement no independence across members is required.

\subsection{The four-color input}
We give the short word calculation of Holroyd and Liggett \cite[Propositions~10 and~11]{HL} in the case we need. A proper word has unequal consecutive letters.

\begin{lemma}[Holroyd--Liggett]\label{hl}
There is a stationary reversible proper four-coloring of $\Z$ in which restrictions to sets at distance greater than one are independent.
\end{lemma}
\begin{proof}
On words over four letters put $B(\varnothing)=1$, set $B=0$ on improper words, and for each nonempty proper word $x$ put $B(x)=\sum_i B(x^{\hat i})$, where the superscript deletes position $i$. For words $x,y$ of lengths $m,n$ we claim
\begin{equation}\label{words}
 F(x,y):=\sum_{a=1}^4 B(xay)
 =2\binom{m+n+2}{m+1} B(x)B(y).
\end{equation}
It suffices to consider proper $x,y$. If both are empty the sum is four. For $x$ nonempty and $y$ empty, deletion of $a$ contributes $3B(x)$. Summing the other deletions without restricting $a$ overcounts by $B(x)$, from deleting the last letter of $x$ when $a$ equals it. Thus $F(x,\varnothing)=\sum_i F(x^{\hat i},\varnothing)+2B(x)$, giving \eqref{words} by induction and also the reversed case.

For $m,n>0$, unrestricted summation in the deletions from $x,y$ overcounts once by $B(xy)$ at each of the two positions next to $a$. Deleting $a$ contributes $2B(xy)$ when the neighbors differ and zero when they agree, in which case $B(xy)=0$. This gives
\[
 F(x,y)=\sum_i F(x^{\hat i},y)+\sum_j F(x,y^{\hat j}).
\]
Induction and Pascal's identity prove \eqref{words}. Hence
$B(x)/(2^m(m+1)!)$ gives consistent interval probabilities by the empty-word cases. They are reversal invariant and determine a stationary law. Dividing \eqref{words} by the normalization for $m+n+1$ shows independence across a single unspecified site. For a finite set of sites, split at a missing site and sum all remaining unspecified letters within the two intervals. Repetition gives independence of its consecutive runs and therefore the desired independence, first for finite sets and then for all sets.
\end{proof}

\subsection{A local law on paths}
Given a locally finite random set $P$, join distinct points at distance at most $L$ to form a graph $G_L(P)$. An equivariant marking below means a probability kernel commuting with all isometries. It need not be sampled by a bounded-radius function of independent labels.

\begin{lemma}\label{mark}
Suppose $P$ is $R$-dependent and $G_L(P)$ has maximum degree at most the integer $\Delta\ge2$. There is an equivariant proper marking with $4^{\Delta^2}$ colors such that the marked process is $(R+2L)$-dependent.
\end{lemma}
\begin{proof}
Give the points independent uniform labels in $(0,1)$ conditional on $P$. Almost surely there are no ties. Orient each edge toward the larger label. Give $u\to v$ the pair of ranks of $v$ among the neighbors of $u$ and of $u$ among the neighbors of $v$, both in increasing label order. For each of the $\Delta^2$ classes there is at most one outgoing and one incoming edge per vertex. The labels rule out directed cycles, so the components in a class are directed paths, including isolated vertices.

Independently in each class and on each path, use the interval law of Lemma~\ref{hl} in path order, using its restriction to a ray or the entire line for infinite paths. Stationarity makes the choice of origin immaterial. The tuple of colors is proper since every edge belongs to a class.

The conditional color law on any finite vertex set in one class is a product over the runs of the \emph{induced} subgraph. Indeed, distinct runs in one path have index distance at least two, and one run is independent of the union of the others. Thus even if two runs connect far away, the law uses only the internal edges and their orientations. These consistent finite probabilities are measurable in the enumerated configuration and labels, so define a measurable kernel by extension.

In a bounded window $A$ the ranks on internal edges require only the labeled input in $A^{+L}$. For two windows more than $L$ apart there is no cross edge. The induced-run formula factors their joint conditional law. At distance greater than $R+2L$ the two labeled input neighborhoods are independent, giving the claim after averaging.
\end{proof}

\subsection{Reducing the number of rounds}
A round permits simultaneous updates at vertices using the current data at that vertex and its neighbors. Thus $k$ rounds on $G_L$ read distance at most $kL$.

\begin{lemma}\label{palette}
A proper coloring as in Lemma~\ref{mark} reduces deterministically to at most $32\Delta$ colors in $2\Delta+3$ rounds.
\end{lemma}
\begin{proof}
For the first two rounds use polynomial color reduction \cite{Lin}. Fix an order in each field used. Over the field of order $q$ equal to the least power of two exceeding $2\Delta^3$, assign the colors distinct polynomials of degree at most $2\Delta^2$. Even binary coefficients suffice. Each vertex takes the first pair on the graph of its polynomial that lies on no neighbor's graph, ordered by argument. Each neighbor rules out at most $2\Delta^2$ arguments by the root bound, leaving a choice. Adjacent vertices take distinct pairs. The palette now has size at most $q^2\le16\Delta^6$. Repeat with degree at most six over the field whose order $Q$ is the least power of two exceeding $6\Delta$. Since $Q^7>16\Delta^6$, there are enough polynomials. This leaves at most $144\Delta^2$ colors.

For the remaining rounds use the affine method of \cite{BEG}. Over the field of order $p$ equal to the least power of two exceeding $16\Delta$, assign distinct affine functions of nonzero slope to the remaining colors. There are $p(p-1)>144\Delta^2$ such functions. All vertices start active. For $2\Delta+1$ distinct successive arguments in fixed order, each active vertex proposes its function value. It freezes permanently at that color if no active neighbor proposes it and no frozen neighbor holds it. A neighbor blocks at most once while active by distinctness of adjacent functions, and at most once after freezing by the nonzero slope of the proposing function. All vertices therefore freeze, and the frozen coloring is proper. Since $p\le32\Delta$, this proves the lemma.
\end{proof}

In particular one may follow the reduced coloring by a sweep in color order, with one round per color. If a round at a vertex uses the data of already processed neighbors and independent local marks, the overall increase in dependence range is at most
\begin{equation}\label{charge}
 2(1+2\Delta+3+32\Delta)L\le72\Delta L.
\end{equation}
This includes the marking cost. If a vertex outputs points up to distance $t$ away, add another $2t$ to read the contributing vertices.

\subsection{An example of the dependence calculation}
Suppose a configuration on the line has consecutive gaps strictly greater than one. Join points at distance at most two. Three points in order cannot have their outer pair joined. Each component is therefore a path, ordered spatially. If we use the four colors directly, without ranks, the conditional coloring law on a window is determined by the distances between points \emph{inside} the window. In particular, let two observed points be separated by distance three. There could be a point halfway between them, putting them on the same path, or there could be no point between them. In both cases the two colors are independent and uniform. The joint law on a union of any number of runs has exactly this consistency. Thus in \eqref{kernel} we have $u=0$, $v=2$. A greedy selection in color order can still transmit dependence, since deciding whether a color-four point survives can require tracing neighbors through three earlier colors. The earlier steps of this calculation are used quantitatively in Proposition~\ref{upper}.

In a general proximity graph the two ranks of an edge may change when one adds a point outside the window. This is the reason for $u=L$ in Lemma~\ref{mark}. The orientation by a single continuous label per point also avoids a cycle-coloring step. High degrees enter the spatial estimate only after this marking. The large number of possible tuples does not by itself increase the range, since all the classes are marked simultaneously. Processing the tuples consecutively would introduce an exponential dependence on $\Delta^2$. The field calculations replace that sweep by a linear number of rounds.

\section{Construction of the nets}\label{construction}

Set
\[
 r=\frac{15}{4},\qquad \alpha=\frac{r}{r-1}=\frac{15}{11},\qquad
 \theta=\frac{11}{8}.
\]
The useful relations are $1+2\theta=r<4$ and $\alpha<\theta$. We first carry out the construction in normed space. We organize its steps to indicate precisely what needs to be replaced in a doubling space.

\subsection{The initial points}
Fix $m>0$ and an integer $n\ge1$, and put $s_j=mr^{j-n}$ for $0\le j\le n$. In $\R^d$ take a homogeneous Poisson process of intensity $1/\operatorname{vol}(B(0,s_0))$. Retain the points with no other point at distance at most $s_0$. These initial points have mutual distances greater than $s_0$ and dependence range $2s_0$. We use independence of Poisson restrictions and the Poisson count formula \cite{LP}.

To see the invariance directly, any pushforward $\nu$ of volume by an isometry gives every ball of radius $t$ the same mass $v_t=\operatorname{vol}(B(0,t))$. For continuous compactly supported $f$, Fubini gives
\[
 \int \frac{1}{v_t}\int_{B(y,t)}f(x)\,dx\,d\nu(y)=\int f(x)\,dx .
\]
As $t\downarrow0$ the left side tends to $\int f\,d\nu$ by uniform continuity and local finiteness. Thus $\nu$ is volume, proving invariance of the initial law.

For each fixed nonempty open ball $U$,
\begin{equation}\label{seed}
 \PP(\text{the initial points hit }U)\longrightarrow 1
 \quad\text{as }n\to\infty .
\end{equation}
Indeed, $U$ contains a number tending to infinity of disjoint balls of radius $2s_0$. In each of them require exactly one point in the concentric ball of radius $s_0/2$ and none in the rest of the larger ball. The point survives and the independent trials have common success probability $2^{-d}\exp(-2^d)$.

The second input from the geometry is the packing bound
\begin{equation}\label{packing}
 \#(P\cap\overline B(x,rs))\le\Delta
 \quad\text{if distinct points of }P\text{ are at least }s\text{ apart}.
\end{equation}
Here one can take $\Delta=\lceil(1+2r)^d\rceil$ by comparing disjoint open balls of radius $s/2$ with the ball of radius $(r+1/2)s$ about $x$. The final step will also use an isometry-invariant full-support Radon measure $\mu$, here volume.

\subsection{Thinning}
At step $j$, $0\le j<n$, color the graph on the current points with $L=s_{j+1}=rs_j$, using Lemmas~\ref{mark} and~\ref{palette}. Start an empty retained set. In increasing color order retain each point having no already retained neighbor, acting simultaneously within a color. The result is independent in the graph, and each discarded point has a retained neighbor. This gives separation strictly greater than $s_{j+1}$, with every current point within $s_{j+1}$ of the next set. Thus \eqref{packing} applies throughout.

Write $P_n$ for the final set. Each initial point has some point of $P_n$ within
\[
 \sum_{j=0}^{n-1}s_{j+1}=\alpha m(1-r^{-n})<\alpha m.
\]
Consequently \eqref{seed} gives, for each $x$ and $\eta>0$,
\begin{equation}\label{hit}
 \PP\big(P_n\cap\overline B(x,\alpha m+\eta)\ne\varnothing\big)\longrightarrow1.
\end{equation}
Even allowing an initial range $2m$, the final range is bounded by
\begin{equation}\label{before}
 R_0=2m+72\Delta\alpha m
\end{equation}
uniformly in $n$, by \eqref{charge}. All laws remain isometry invariant.

\subsection{Passing to a limit}
We give the compactness argument also for later use on the line.

\begin{lemma}\label{compact}
In a proper separable space let $P_n$ be invariant random configurations with mutual distances at least $m$ and common dependence bound $R_0$. Suppose \eqref{hit} holds with some fixed $\alpha>0$. A subsequential weak limit in the vague topology exists and is invariant and $R_0$-dependent. Almost surely it has mutual distances at least $m$ and its closed $\alpha m$-balls cover the space.
\end{lemma}
\begin{proof}
Configurations with mutual distances at least $m$, including the empty configuration, form a compact metrizable space in the topology of integrals against continuous compactly supported functions. Indeed, compactness of each closed ball gives a uniform finite packing bound there. On successively larger closed balls around one origin, extract a diagonal subsequence on which the finite configurations converge, taking constant cardinality and then limits of lists in each ball. The separations persist. On interiors the limits agree by tests supported there, so they give a single vague limit. On these uniformly locally bounded configurations a countable family of tests suffices, by uniform approximation on a compact exhaustion. This gives metrizability and hence weak subsequential compactness of the laws.

Isometries act continuously. Hitting a fixed closed ball is a closed condition, since witnessing points have a convergent subsequence there and any such limit belongs to the vague limit by testing in small neighborhoods. Thus \eqref{hit} and the closed-set inequality for weak convergence give probability one of hitting each indicated ball. Take $x$ in a countable dense set and $\eta>0$ rational. Continuity of the distance function now gives distance at most $\alpha m$ everywhere, attained by properness and closedness.

For Borel sets at distance greater than $R_0$, choose open neighborhoods $U,V$ still more than $R_0$ apart. If $f,g$ are nonnegative continuous functions compactly supported in $U,V$ respectively, independence gives
\[
 \E\exp(-P_n f-P_n g)=\E\exp(-P_n f)\,\E\exp(-P_n g),
 \qquad P_n f=\int f\,dP_n .
\]
Bounded continuity passes this identity to the limit. Taking nonnegative linear combinations within each family and using uniqueness of joint Laplace transforms gives independence of all finite lists of these integrals. They generate the restriction sigma fields, since counts in relatively compact open subsets are limits of such integrals and determine the remaining Borel counts by a monotone class argument. This proves the assertion for the original sets as well.
\end{proof}

\subsection{Strict separation and exact covering}
Let $P$ be the limit in Lemma~\ref{compact}. Points of $P$ at distance exactly $m$ could violate the required separation. Use $P$ only as a set of centers. The open balls $U_x=B(x,\theta m)$ for $x\in P$ cover $X$ because $\theta>\alpha$. Give the centers a reduced coloring at radius $L=rm=(1+2\theta)m$, allowed by \eqref{packing}. For each center $x$, independently conditional on the marked configuration, take a sequence of independent samples with law
\[
 \mu(\,\cdot\,\cap U_x)/\mu(U_x).
\]
This is an equivariant kernel, measurable in $x$ by integration of the ball indicator. Every denominator is positive and finite.

Start the output empty. Process the balls in color order. In a ball, scan its sequence in order and accept a sample exactly when its distance from every earlier accepted point, including those already accepted in that ball, exceeds $m$. Balls of the same color may be processed simultaneously, since their centers are more than $(1+2\theta)m$ apart. Thus strict separation holds. Each ball has finitely many acceptances by packing, and all acceptance decisions are measurable by the recursion on colors and sample indices.

Almost surely every sequence is dense in its open ball, by full support, a countable base, and countability of the centers. If some $z\in U_x$ were farther than $m$ from the final output, the same would hold on a nonempty open subset of $U_x$. A sample there would have been accepted. This proves covering, since the separated output is closed and nearest points exist. In particular no boundary regularity of the measure is required.

Only balls with centers within $L$ can affect one another's decisions. The sequence in one ball can be treated as a single mark even though its full infinite list is available. The output in a bounded window uses contributing centers within $\theta m$ of it. Applying \eqref{charge} and \eqref{before} gives the range bound
\[
 2m+72\Delta(\alpha+r)m+2\theta m<380\Delta m.
\]
This proves the first assertion of Theorem~\ref{net}.

\subsection{Complete doubling spaces}
A complete doubling space is proper, since iteration of the covering property gives total boundedness of every ball. It is separable by exhaustion. Three iterations cover a closed ball of radius $rs$ by at most $\lfloor D\rfloor^3$ closed balls of diameter at most $2rs/8<s$. Thus \eqref{packing} holds for $\Delta=\max(2,\lfloor D\rfloor^3)$. We supply the other two inputs.

\begin{lemma}\label{measure}
Every nonempty proper separable metric space admits a full-support Radon measure invariant under all its isometries.
\end{lemma}
\begin{proof}
Let $G$ be the group of surjective isometries with the topology of uniform convergence on compact sets. This is a metrizable group, using a compact exhaustion. Indeed composition is continuous by the distance-preserving property, and convergence $g_j\to g$ gives uniform convergence of inverses on $K$ by testing on $g^{-1}K$. Fix $o\in X$. The set of $g$ with $d(go,o)\le M$ is compact. For any sequence there, images of each point under the maps and their inverses remain in a compact ball. Extract a subsequence converging in both directions on a countable dense set. The isometry property extends the limits to isometric embeddings and gives uniform convergence on compacta by finite nets. The two limits are inverses by composition. This proves compactness and hence local compactness of $G$.

Take left Haar measure on $G$ \cite{Folland}. For a dense sequence $(x_i)_{i\ge1}$ push this measure forward by $g\mapsto gx_i$, obtaining $\mu_i$. Preimages of compact sets are compact by the displacement bound just proved. Each $\mu_i$ is therefore locally finite and invariant, and gives positive measure to every neighborhood of $x_i$. Set
\[
 \mu=\sum_{i\ge1}\frac{2^{-i}\mu_i}{1+\mu_i(\overline B(o,i))}.
\]
The tail on any fixed bounded set is summable. The resulting locally finite Borel measure is Radon on this proper separable space and has the required invariance and support.
\end{proof}

For the initial process take $n$ independent Poisson processes of intensity measure $\mu$, one per round. In a round consider only points having no other arrival within $s_0$ in that round, counting multiplicities, and add them if farther than $s_0$ from all earlier additions. This produces a simple set even at atoms. Strict separation at scale $s_0$ is immediate. To read one round in a window, one needs that round's arrivals and the earlier output within $s_0$ of the window. Induction gives a reading radius at most $ns_0$ in the independent inputs and hence a dependence range $2ns_0\le2m$.

For $U=B(x,u)$ take $V=B(x,u/3)$. In each round the probability of one arrival in $V$ and none in $U\setminus V$ is $\mu(V)\exp(-\mu(U))>0$. For all sufficiently large $n$, $s_0<u/3$, so this event supplies an isolated arrival. If it is blocked, the earlier point blocking it already lies in $U$. The probability that none of the $n$ independent trials succeeds tends to zero, proving \eqref{seed}. The thinning, limit and final sampling now apply verbatim. This completes Theorem~\ref{net}.

\subsection{Scale choice and examples}
The three covering iterations in this proof serve two purposes. For a general scale ratio $r'>1$, the displacement estimate is $\alpha' m$ with $\alpha'=r'/(r'-1)$. If the sampling balls have radius $\theta' m$, one needs $\alpha'<\theta'$ for open covering and $1+2\theta'\le r'$ to use the same graph bound at the last step. These conditions can be met precisely when
\[
 (r'-1)^2>2r',\qquad\text{or equivalently}\qquad r'>2+\sqrt3.
\]
On the other hand, three iterations with closed balls directly prove the desired packing estimate when $r'<4$. This leaves the nonempty interval $(2+\sqrt3,4)$. The values used above lie strictly inside the relevant inequalities. This calculation only optimizes the number of covering iterations in this particular argument.

Here are three different ways the hypotheses can be used.
\begin{enumerate}
\item In the plane with the sup norm the closed ball is a square and can be covered by four closed squares of half the radius. The doubling proof takes $\Delta=64$, whereas the volume estimate in \eqref{packing} gives $\Delta=73$. In fact a square of side $2rs$ can be divided into $8^2$ pieces each of sup diameter strictly less than $s$. Boundary choices in that subdivision affect only the counting estimate. No subdivision is part of the random construction.
\item On $\Z^d$ with the sup distance, if $1\le m<2$ the net condition says exactly that one has a maximal independent set in the graph joining distinct vertices at sup distance one. The resulting law has all spatial symmetries of this metric. On this discrete space the initial points can simply be all vertices whenever $s_0<1$. In the sampling procedure repeated arrivals at an atom cause no problem, since a coincident point is always rejected once one copy has been taken.
\item Consider the space of infinite binary sequences, giving two different sequences distance $2^{-k}$ when they have exactly $k$ common initial bits. The common-prefix cylinders show completeness by stabilization of initial bits and show doubling with $D=2$. For $m=2^{-k}$ the net must pick exactly one representative from each length-$k$ cylinder. Choosing them independently with fair remaining bits is isometry invariant, since isometries permute the cylinders and preserve the equal-mass subdivisions within them. This example has range $m$ directly. It illustrates why the uniform polynomial bound need not be close to a sharp bound on an individual space.
\end{enumerate}

\section{Extensions of separated sets and conditional laws}\label{completion}

Fix one of the spaces in Theorem~\ref{net} and use the corresponding integer $\Delta$ from \eqref{packing}. We separate two issues. The first concerns how the net can depend on a prescribed set of points. The second concerns what information the exterior of a bounded window can reveal about the new points inside it.

\subsection{Extending a prescription}

\begin{theorem}\label{extend}
There is an equivariant kernel which, given any configuration $S$ of mutual distances strictly greater than $m$, produces an $m$-net $P$ containing $S$. It has the following properties.
\begin{enumerate}
\item The same auxiliary randomness can be used for any two prescriptions. If $S,S'$ agree on $A^{+280\Delta m}$, the two completions agree on $A$ almost surely.
\item If $S$ is part of a random input of dependence range $R$, the joint input and completion have range at most
\begin{equation}\label{extensionbound}
 \max\{R,101\Delta m\}+280\Delta m .
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Independently of the prescription, generate the centers from Lemma~\ref{compact} in the construction of Theorem~\ref{net}. Their range in \eqref{before} is at most $101\Delta m$. Generate the reduced colors and the sampling sequences exactly as in the final sampling step there. For this step alone, start the output with $S$. All previous separation and covering arguments hold. In particular, a candidate in a putative uncovered open region of a sampling ball could not have been blocked by $S$.

For the first assertion, use the same centers, colors and samples in both runs. Acceptance in a ball at $x$ can inspect $S$ only within $(1+\theta)m$ of $x$. The inspection of earlier sampling balls follows a chain of at most $32\Delta$ steps of length $rm$, decreasing strictly in color. Including the initial distance $\theta m$ to find a contributing ball, a sufficient radius for reading the prescription is
\[
 (1+2\theta+32\Delta r)m\le 280\Delta m.
\]
This also proves measurability of the kernel, since the countably many draws and successive acceptance tests are measurable.

For the second assertion, before coloring, the joint input and independent center process have the maximum of their two range bounds. The marking, recoloring and sampling sweep have total cost at most $72\Delta r m$ by \eqref{charge}, which also works in the presence of input data carried unchanged through each step. To include reading the prescribed points near a ball, one can first attach to each center the part of $S$ within $(1+\theta)m$, at cost $2(1+\theta)m$. Reading the output near a window adds $2\theta m$. The extra cost beyond the maximum is at most
\[
 (72\Delta r+2+4\theta)m\le280\Delta m.
\]
All random inputs other than the prescription are chosen independently of the given data, and all uses of those data have been included in this bound.
\end{proof}

In the first assertion the input sets can be deterministic and highly nonuniform. For a deterministic $S$ the law has every symmetry preserving $S$. As an example, prescribe a row of points of spacing $2m$ along a line in the Euclidean plane. The kernel completes the row to a net of the entire plane whose law is invariant under the translations along the row by multiples of $2m$ and the reflection in the line. If one changes the prescription on just one bounded portion of the row, subject to separation, the coupling leaves the configuration unchanged outside a bounded neighborhood of that portion. Randomly translating a deterministic row by a single global random offset would in general violate the finite-dependence hypothesis for the input in part 2.

\begin{corollary}\label{nested}
Let $m_0>0$ and $0<m_{j+1}\le m_j/2$ for $j\ge0$. There are jointly isometry-invariant exact $m_j$-nets $P_j$ satisfying $P_j\subset P_{j+1}$ for every $j$. The full sequence has range at most
\[
 380\Delta m_0+280\Delta\sum_{j\ge1}m_j.
\]
\end{corollary}
\begin{proof}
Use Theorem~\ref{net} at the first scale and then Theorem~\ref{extend} with prescription $P_j$ at scale $m_{j+1}$. Carry the whole prefix along as the input, using fresh independent randomness for the next step. An upper bound starting at $380\Delta m_0$ and increased by $280\Delta m_{j+1}$ at each step dominates the other term $101\Delta m_{j+1}$ inside the maximum in \eqref{extensionbound}. The uniform bound for finite prefixes passes to the full sequence.
\end{proof}

This bound is at the scale of the coarsest prescription. In Section~\ref{partitions} we will also construct nested partitions with a bound at the scale of \emph{any} chosen level, using independent center sets in place of nested ones.

\subsection{Absolute continuity given the exterior}
Let $\Pi_W$ be the law of a Poisson counting measure of intensity $\mu|_W$ on a bounded Borel window $W$. Here $\mu$ is the full-support measure used in sampling. The measure may have atoms, so $\Pi_W$ may allow multiple arrivals. We write $\mathcal L$ for law.

\begin{theorem}\label{conditional}
The net in Theorem~\ref{net} can be chosen so that for each bounded Borel $W$,
\begin{equation}\label{condlaw}
 \mathcal L(P|_{W^c},P|_W)
 \ll \mathcal L(P|_{W^c})\otimes\Pi_W .
\end{equation}
In particular the conditional law in $W$ given the entire exterior is almost surely absolutely continuous with respect to $\Pi_W$. For inputs in a standard Borel space in Theorem~\ref{extend}, the same conclusion holds for the added points $P\setminus S$ with the original input also included in the conditioning.
\end{theorem}

A joint absolute continuity statement is important here. Absolute continuity in every bounded window, considered without exterior information, would not by itself imply \eqref{condlaw}. An infinite list of observations can locate a hidden continuous random variable exactly. In the present construction, after other draws have been fixed, the choices outside the window that can be affected by finitely many relevant draws have only countably many possible outcomes.

\begin{proof}
Write $Y$ for the added configuration and $Z$ for the original input together with $Y|_{W^c}$. We include the case of no prescription. Suppose $B$ is a measurable set with $(\mathcal L(Z)\otimes\Pi_W)(B)=0$. By Fubini we can discard a null set of $Z$-values and assume
\begin{equation}\label{sections}
 \Pi_W(B_z)=0\quad\text{for every }z,\qquad B_z=\{\xi:(z,\xi)\in B\}.
\end{equation}
For each finite $k$, \eqref{sections} implies
\[
 \mu^{\otimes k}\left\{(x_1,\ldots,x_k)\in W^k:
       \sum_{\ell=1}^k\delta_{x_\ell}\in B_z\right\}=0,
\]
where $\delta_x$ denotes a point mass. This follows by retaining the $k$-point term in the Poisson expansion, with weight $\exp(-\mu(W))/k!$. For $k=0$ the empty configuration is excluded by \eqref{sections}.

Condition on the input and on all centers and their colors. Enumerate the candidate draws by the center index and the positive integer position in that center's sequence. The draws are independent with laws absolutely continuous with respect to $\mu$. The indices of the accepted draws in $W$ form a finite set almost surely, by packing. There are countably many possibilities for this index set.

Fix one such set $I$ of size $k$. Freeze all draws whose indices are outside $I$. As the remaining $k$ draws vary, only finitely many centers can have their decisions altered. In fact any such center is reached from a center in $I$ by a chain of increasing colors, of length at most $32\Delta$ and steps at most $rm$. The centers are locally finite. This conclusion bounds the number of affected centers even if many of the infinitely many tests within a single ball change their answers.

On the event that $I$ is exactly the accepted index set in $W$, every added exterior point is one of the frozen draws. At unaffected centers the entire accepted list is fixed. At each affected center the list of accepted exterior points is a finite subset of a fixed countable list, since the ball has finite packing number. It follows that on this event $Z$ takes at most countably many values for the frozen data. This argument does not require a measurable enumeration of the possible $Z$-values.

For each such value $z$ the remaining draws are tested against a $\mu^{\otimes k}$-null set by \eqref{sections}. Their joint law before the acceptance test is absolutely continuous with respect to this product. A countable union of null sections is null. Integrating over the frozen draws and then the centers and input, and summing over $I$, gives
$\PP((Z,Y|_W)\in B)=0$. This proves the product domination. The configuration spaces are standard Borel by the countable encoding above, and the Radon--Nikodym derivative in the product gives a version of the conditional density by integration in the second variable.
\end{proof}

For Lebesgue measure this gives ordinary joint densities of the coordinates conditional on the exterior and on a fixed positive number of interior points, whenever that number has positive conditional probability. For example, in Euclidean space almost surely no $d+1$ distinct points of the net lie in a common affine hyperplane and no $d+2$ lie on a common Euclidean sphere. For a finite list sampled with Lebesgue density, successive affine spans of fewer than $d+1$ points have measure zero. After $d+1$ affinely independent points the unique sphere through them has measure zero as well. Apply the theorem on an increasing countable exhaustion by bounded balls. The density assertion does not give equivalence to a Poisson law. Most obviously, configurations violating separation have probability zero under the net law even in a window where the Poisson law gives them positive probability.

\section{Random nested partitions}\label{partitions}

A small ball need not lie in one Voronoi cell of a net. With several scales, there is a way to allocate whole regions through their finer descendants. Random dyadic systems with controlled boundary probabilities were developed for metric spaces by Hyt\"onen and Martikainen \cite{HM} and Hyt\"onen and Kairema \cite[Theorems~2.2, 5.1 and~5.6]{HK}. Independence of choices at non-neighboring reference points is discussed in \cite[Remark~6.7]{HK}. We give a version with an isometry-invariant law in which all finer levels together have finite spatial dependence. The use of independent spatial priorities at each level allows a boundary estimate and a dependence estimate in the same construction.

Let $m_j=64^{-j}m_0$, $m_0>0$, $j\in\Z$. A labeled partition at level $j$ has a locally finite set of centers $P_j$ and one Borel cell $Q_j(z)$ for each $z\in P_j$. The cells partition $X$. Write $F_j(z)$ for their closures. Nesting means that every cell at level $j+1$ is contained in its assigned parent cell at level $j$.

We specify what can be observed in a window $A$. At each level we observe the centers in $A$, the labels $z$ of cells containing specified points of $A$, and the closed cells meeting compact sets $K\subset A$, with their labels. More explicitly, the last observation is the counting measure on centers $z$ such that $F_j(z)\cap K\ne\varnothing$. We take the sigma field generated by these observations, over all the indicated points, compact sets and levels. The closed cells include all ties. No choice of representatives modulo a reference measure is needed to observe them.

\begin{theorem}\label{dyadic}
In the setting of Theorem~\ref{net}, there is a jointly isometry-invariant random system of nested partitions indexed by $j\in\Z$ with the following properties.
\begin{enumerate}
\item The centers $P_j$ are $m_j$-nets, and
\[
 \overline B(z,m_j/8)\ \subset\ Q_j(z)\ \subset\ F_j(z)
 \ \subset\ \overline B(z,3m_j).
\]
The interiors of the closed cells at a fixed level are disjoint.
\item For each $j$, observations on levels $j,j+1,\ldots$ together have dependence range at most $400\Delta m_j$.
\item For $x\in X$ and $0<t\le1/16$, the probability that $\overline B(x,t m_j)$ meets two or more closed cells at level $j$ is at most
\begin{equation}\label{boundaryestimate}
 (16t)^\gamma,\qquad
 \gamma=\frac{-\log(1-1/\Delta)}{\log 64}.
\end{equation}
\end{enumerate}
On levels $j\ge0$ one may require nested center sets as in Corollary~\ref{nested}, keeping parts 1 and 3 and a joint range bound $400\Delta m_0$ for the whole system.
\end{theorem}

The dependence statement in part 2 includes deterministic point evaluations in every Borel set, in the same sense as for a random field. We give a simultaneous assignment on all of $X$ even at exceptional boundary points. For the two-sided system the boundary assignment there can use coarser information, which is why the observation convention is specified.

\subsection{Parent rule}
For $j\in\Z$ take independent nets from Theorem~\ref{net}. For the last assertion of Theorem~\ref{dyadic} take instead the nested nets from Corollary~\ref{nested}. Conditional on the entire sequence of sets, mark all centers with independent continuous uniform priorities. A point occurring at several levels has a fresh priority at each. Almost surely all priorities are distinct.

For $y\in P_{j+1}$ assign the parent in $P_j$ by the following rules.
\begin{enumerate}
\item If a center of $P_j$ lies within $m_j/4$ of $y$, use that center.
\item Otherwise use the center of smallest priority among those within $2m_j$.
\end{enumerate}
The first case is unambiguous by separation. In the second case there is a finite nonempty list by covering and local finiteness. Each parent has finitely many children. Every center has at least one child, since a point of $P_{j+1}$ lies within $m_j/64$ of it. A descendant at level $k>j$ is at distance at most
\[
 \sum_{l=j}^{k-1}2m_l<\frac{128}{63}m_j
\]
from its ancestor at level $j$.

\subsection{Closed cells as limits of descendants}
Let $D_{j,k}(z)\subset P_k$ be the descendants of $z$ at level $k\ge j$, with $D_{j,j}(z)=\{z\}$. Define
\begin{equation}\label{closedcell}
 F_j(z)=\bigcap_{n>j}\overline{\bigcup_{k\ge n}D_{j,k}(z)} .
\end{equation}
These are nonempty compact sets, contained in $\overline B(z,(128/63)m_j)$. They cover $X$ at each level $j$. Indeed, for each $x$ choose points within $m_k$ of $x$ at increasingly fine levels. Their level-$j$ ancestors range over a bounded and hence finite subset of $P_j$. A subsequence with constant ancestor witnesses \eqref{closedcell}. The same finite-choice argument for children gives
\begin{equation}\label{unionchild}
 F_j(z)=\bigcup_{y:\,\mathrm{parent}(y)=z} F_{j+1}(y).
\end{equation}
All families of closed cells at a fixed level are locally finite.

Suppose $d(x,z)\le m_j/8$. Any $y\in P_{j+1}$ with $x\in F_{j+1}(y)$ has
\[
 d(y,z)\le(2/63+1/8)m_j<m_j/4.
\]
It therefore has parent $z$. By \eqref{unionchild} the only closed cell at level $j$ containing $x$ is $F_j(z)$. More generally, the entire ball of radius $m_k/8$ around a level-$k$ descendant belongs uniquely to the closed cell of its level-$j$ ancestor. Since such descendant centers approach every point of $F_j(z)$, the portion unique to that closed cell is dense in it. This portion is open by local finiteness of the other closed cells. In particular distinct closed cells cannot have intersecting interiors. Any partition assigning each point to one of the containing closed cells has exactly these closures.

For later measurability assertions, for a nonempty compact $K$ the hit test for $F_j(z)$ is
\begin{equation}\label{hitcell}
 \liminf_{k\to\infty}\min_{y\in D_{j,k}(z)}\dist(y,K)=0 .
\end{equation}
The forward implication follows from \eqref{closedcell}, and the reverse follows by extracting a convergent subsequence of the descendants close to $K$. The right side uses a countable family of measurable finite searches. Taking $K=\{x\}$ gives a test jointly measurable in the data and $x$.

\subsection{Boundary probabilities}
Fix $x\in X$, and condition on every center set. At level $l$ choose a nearest center $z_l$ of $P_l$ to $x$, breaking any tie for this proof by a fixed measurable order independent of priorities. Consider the event that $z_l$ has smallest priority among the centers in $\overline B(x,3m_l)$. This event has conditional probability at least $1/\Delta$ by \eqref{packing}. The events for different $l$ are conditionally independent.

On this event every $y\in P_{l+1}$ within $m_l/8$ of $x$ has parent $z_l$. If a parent is forced by the first rule, that center is within $3m_l/8$ of $x$, and by separation it must be the unique nearest center. Otherwise $z_l$ is eligible, since $d(y,z_l)\le 9m_l/8$, and every competitor lies in $\overline B(x,3m_l)$. Consequently every point of $\overline B(x,m_l/16)$ belongs to a unique level-$l$ closed cell, the same one for the whole ball. Indeed its possible level-$(l+1)$ centers are within
\[
 (1/16+2/63)m_l<m_l/8
\]
of $x$. Uniqueness propagates to all coarser levels by \eqref{unionchild}.

For $t$ as in the theorem, let $N=\lfloor\log_{64}(1/(16t))\rfloor$. A success at any level $l=j,\ldots,j+N$ suffices, since $tm_j\le m_l/16$. Hence the conditional probability of a ball meeting two closed cells at level $j$ is at most
\[
 (1-1/\Delta)^{N+1}\le(16t)^\gamma.
\]
This proves \eqref{boundaryestimate}, including its conditional version given all center sets. In particular any deterministic $x$ lies almost surely in a unique closed cell at each level.

\subsection{Allocating ties at every point}
For levels starting at zero choose the lowest-priority containing cell at level zero, and thereafter choose the lowest-priority containing child of the previously chosen cell. Equation~\eqref{unionchild} guarantees a choice at each step. These rules are Borel by the hit tests and local finiteness.

For the two-sided system, take a compact ball $K=\overline B(o,L)$ with $L>0$. For sufficiently negative $j$ the bound \eqref{boundaryestimate} applies with $t=L/m_j$. The sum of these bounds over such $j$ is finite. Almost surely, at every sufficiently coarse level, just one closed cell meets $K$ and therefore contains $K$. Using a countable exhaustion by such balls shows that simultaneously for all $x$ there is a unique containing cell at all sufficiently coarse levels. The event just described may equivalently be expressed by requiring this property for every bounded set, so the event is invariant under isometries.

At $x$ and level $j$ start the child rule at any earlier level at which $x$ belongs to a unique closed cell. Starting farther back with another such level gives the same result, since any chain of choices must pass through the unique containing cell at the later starting level. This is a Borel rule, for example by first searching backward for uniqueness and then proceeding forward. It gives the required consistent nested allocation. Every step of the construction commutes with isometries of the marked data, including at points where ties occur. The auxiliary order used in the boundary estimate plays no role in the construction.

\subsection{Dependence of the partition data}
For a bounded window $A$ and levels $l\ge j$, the closed-cell observations can be computed from the marked centers at levels $j,j+1,\ldots$ in $A^{+10m_j}$. To check this, a possible label $z$ of a level-$l$ cell meeting $A$ is within $3m_l$ of $A$. Its descendants are within $3m_l$ of $z$. To recognize all immediate children of a candidate ancestor, list the next centers within twice the current scale and check the competing parents within twice that scale of each listed child. The total distance from $A$ is bounded by $3m_l+3m_l+4m_l\le10m_j$. Iterating this test gives every finite list in \eqref{hitcell}. The same radius reads the centers in $A$.

In the two-sided system, the independent marked levels from $j$ onward have joint range $380\Delta m_j$. The preceding radius gives range at most $(380\Delta+20)m_j\le400\Delta m_j$. Each specified point evaluation agrees almost surely with the label of its unique closed cell. Any finite list of evaluations can therefore be included with the same bound. A monotone class argument extends this to the generated sigma fields, including in unbounded windows. No simultaneous uniqueness assertion over an uncountable window is used in this argument.

For the version starting at zero, the marked center sequence has range at most
$(380+280/63)\Delta m_0$ by Corollary~\ref{nested}. The child rule, including all boundary choices, uses the same $10m_0$ reading radius. Since $\Delta\ge2$, the sum of the preceding range and $20m_0$ is at most $400\Delta m_0$. This proves Theorem~\ref{dyadic}.

\subsection{Two consequences}
Let $\nu$ be a fixed locally finite Borel measure. At each level the set where two closed cells overlap has $\nu$-measure zero almost surely. This follows from \eqref{boundaryestimate} by letting $t$ decrease to zero at a fixed $x$, applying Fubini on compact balls, and exhausting the space. The conclusion holds simultaneously at all levels. Thus the dependence bound for the two-sided system also holds for integrals against $\nu$ of bounded measurable functions of cell labels on bounded windows. The integrals agree almost surely with those computed by the local closed-cell tests, ignoring ties.

For a bounded nonempty deterministic set $A$ of diameter $u>0$ and a level $j$ with $m_j\ge16u$, choose $x\in A$. With probability at least $1-(16u/m_j)^\gamma$ the entire compact ball $\overline B(x,u)$ is contained uniquely in a single closed cell. In particular all points of $A$ receive the same label. At the same time, any two points farther apart than $6m_j$ must have different labels. This gives a quantitative distinction between the scales at which a fixed pair is certainly separated and at which its separation probability is small.

\section{The line and the circle}\label{line}

\subsection{Forbidden distances and subdivision}
Set $k=\lceil a/(b-a)\rceil-1$. No two points in a configuration with gaps in $(a,b)$ have distance in the nonempty interval
\[
 (kb,(k+1)a).
\]
Indeed, a sum of at most $k$ gaps is at most $kb$ and a sum of more gaps exceeds $(k+1)a$. Every open interval of positive length is hit with positive probability under a stationary law of the stated kind, since countably many translates cover the line. If $R<(k+1)a$, take two small open intervals whose cross distances all belong to the forbidden interval and exceed $R$. Independence would give positive probability of hitting both. This proves the first lower bound in \eqref{bounds}.

For a direct existence proof at the correct scale, use Theorem~\ref{net} with $m=1/\delta$. Each gap $u\in(m,2m]$ satisfies $u/a-u/b>1$. Divide it into $\lfloor u/b\rfloor+1$ equal pieces. Each has length in $(a,b)$ and the operation respects reflection and translation. It reads at most $2m$ beyond an observation window. The sharper bounds will come from the following optimization problem.

\subsection{A variational problem}
Write $\T=\{z\in\mathbb C:|z|=1\}$ with shorter-arc distance in radians. For a process indexed by $\R$, dependence refers to independence of the sigma fields of evaluations on separated sets.

\begin{definition}\label{phasedef}
Let $\rho$ be the infimum of dependence ranges of continuous $\T$-valued processes $Z$ on $\R$ with the following properties.
\begin{itemize}
\item The law is stationary and invariant under multiplication of the entire path by any fixed element of $\T$.
\item Almost surely the path is $\pi$-Lipschitz in angular distance.
\end{itemize}
For $\rho_{\sym}$ also require invariance under $Z(t)\mapsto\overline{Z(-t)}$.
\end{definition}

The path space with this Lipschitz bound is compact metrizable for uniform convergence on compacta, by Arzel\`a--Ascoli and a diagonal argument. Its symmetries act continuously. If laws converge weakly and their ranges tend to $R$, the limit is $R$-dependent. Indeed, for finite lists of times separated by more than $R$, bounded continuous functions of their values factor in expectation eventually, and the factorization passes to the limit. Cylinder events suffice for the sigma fields of arbitrary sets. Hence the two infima are attained once they are finite.

\begin{proposition}\label{upper}
One has $\rho\le\rho_{\sym}\le17$.
\end{proposition}
\begin{proof}
We first construct a stationary reflection-invariant configuration on the line with gaps in $[1,4]$ and range at most $12$. Start as in Section~\ref{construction} with $s_0=2^{-n}$, and thin through scales $s_j=2^js_0$ up to $s_n=1$. When the current separation is strictly greater than $s_j$, edges of length at most $L=2s_j$ can join only consecutive points. The proximity graph is already a union of paths. Mark each independently by Lemma~\ref{hl} in increasing spatial order. Reversibility preserves reflection invariance.

The induced runs on a finite set are determined just by distances within that set. Thus the conditional marking law in a window depends only on the points inside, and the law factors between windows farther apart than $L$. By the argument of Lemma~\ref{mark}, the marked range is at most $\max(R,L)$ for an input of range $R$. In the greedy selection the first color needs no neighbors and each further color adds at most $L$ to the reading distance. The new range is at most $\max(R,L)+6L$. Starting at $2s_0$, the successive upper bounds dominate the next $L$ since $6L\ge2L$. The final bound is therefore
\[
 2s_0+6\sum_{j=0}^{n-1}2s_j=2s_0+12(1-s_0)\le12.
\]
Total displacement is less than two. Lemma~\ref{compact} gives a limit with separation at least one and covering radius at most two, as claimed.

Mark the limiting points independently and uniformly on $\T$. On each gap stay at the left label up to the centered subinterval of length one, travel along the shortest arc at constant speed on that subinterval, then stay at the right label. Almost surely there are no antipodal ties. This gives a path of speed at most $\pi$, with the symmetries in Definition~\ref{phasedef}, including conjugate time reversal. In a transition both endpoints are within $4/2+1/2=5/2$ of the observation time. Outside a transition the nearest label suffices and is within two. This rule is local since a transition can be recognized from the consecutive pair inside that radius. The path thus has range at most $12+5=17$.
\end{proof}

\subsection{From paths to point sets}
Take a minimizing path law in either class, of range $H$, and choose $0<\eta<1$. Define the point set
\begin{equation}\label{cross}
 \{t\in\R:\ \ee^{2\pi i\omega t}Z((1-\eta)\delta t)=1\}.
\end{equation}
To check its gaps, lift the argument of the product to a continuous real function in turns. A lift of $Z$ in turns is $1/2$-Lipschitz, first on short intervals by the angular bound and then globally by subdivision. Thus every secant slope of the lifted product belongs to
\[
 [\omega-(1-\eta)\delta/2,\ \omega+(1-\eta)\delta/2]
 \subset (1/b,1/a).
\]
The lift is strictly increasing and unbounded in both directions. Consecutive integer crossings give gaps strictly in $(a,b)$. Stationarity follows from stationarity and common rotation invariance of $Z$. Conjugate time reversal of $Z$ reflects the point set.

In an open window, counts on compact subintervals of length less than $a$ are determined by whether the minimum distance of the product to $1$ is zero there. Such tests determine all counts in the window, for example by subdivision with singleton endpoint corrections and exhaustion. Hence the restriction there uses only path values in the correspondingly scaled window. Enlarging separated Borel sets slightly to open ones proves dependence range $H/((1-\eta)\delta)$. Letting $\eta\downarrow0$ proves both asserted upper bounds in terms of the minima.

\subsection{From point sets to paths}
Given a stationary process as in Theorem~\ref{range} with dependence range $R$, on each consecutive interval $[x,y]$ put
\[
 U(t)=\exp\left(2\pi i\frac{t-x}{y-x}\right),\qquad
 Z(s)=\ee^{-2\pi i\omega s/\delta}U(s/\delta).
\]
The formulas for $U$ agree at endpoints. The process $U$ is stationary and each of its marginals is uniform on $\T$. Indeed, for a continuous test function each complete gap contributes its length times the uniform circle average to the time integral. The discrepancy on an interval of length $T$ comes only from the two boundary gaps and is at most $4b$ times the supremum norm. Take expectations, divide by $T$, and let $T\to\infty$.

The process $Z$ still has uniform marginals. The speed on each rescaled interval is bounded by $\pi$ since $|(y-x)^{-1}-\omega|\le\delta/2$. Its range is at most $\delta(R+2b)$ since the bracketing points are within $b$ of $t$. Reflection of the original set gives conjugate time reversal. For every real $h$,
\begin{equation}\label{shift}
 Z(\cdot+h)\ \stackrel{\rm law}{=}\ \ee^{-2\pi i\omega h/\delta} Z(\cdot).
\end{equation}

Now take a sequence of parameters with $b/a\to1$ along which the relevant normalized infimum tends to its lower limit. Choose processes with $\delta R$ within a vanishing error of the normalized infimum. Along a subsequence the laws of $Z$ converge on the compact path space. Since $b\delta=b/a-1\to0$, the limiting range is at most that lower limit. To obtain invariance under a fixed common rotation $\ee^{i\varphi}$, use \eqref{shift} with $h=-\varphi\delta/(2\pi\omega)\to0$. The uniform Lipschitz bound makes these shifts tend to the identity on compact time intervals. For a fixed time shift, take a further subsequence on which the rotations in \eqref{shift} converge. The limiting law is invariant under that rotation and hence under the shift. The extra symmetry, when imposed, passes to the limit directly. This yields an admissible law for Definition~\ref{phasedef}, proving the reverse inequalities needed for \eqref{limit}.

\section{The cost of prescribing the intensity}\label{rates}

This section gives lower bounds which distinguish the two ends of the admissible intensity interval. In the following two sections we give matching order bounds and identify the limits in Theorem~\ref{profileintro}. Use $\ell=1/b$, $u=1/a$, so $\delta=u-\ell$. For a stationary simple process $P$ on $\R$ write
\[
 N(s,t]=\#(P\cap(s,t]),\qquad \lambda=\E N(0,1].
\]
For the gap processes under consideration, these counts are bounded on bounded intervals. Translation invariance and additivity give $\E N(s,t]=\lambda(t-s)$, first for rational lengths and then for all lengths by monotonicity. The expected number of points in any Borel set is therefore $\lambda$ times its Lebesgue measure. Deterministic endpoints have zero probability of being points.

\subsection{Lift increments and the mean rate}
For a continuous circle path $Y$ write $L_Y(s,t)$ for its signed increment in turns between $s$ and $t$, using a continuous lift divided by $2\pi$. The result is independent of the choice of lift. On an interval with a common Lipschitz bound it is a continuous function of the path in the uniform topology. Indeed, use a fixed partition fine enough that the variation in each subinterval is less than a quarter turn. The increment is the sum of the continuous signed shorter-arc increments along the partition. In particular, for laws on a fixed Lipschitz class, weak convergence gives convergence of expected increments on each compact interval.

If the law of a Lipschitz process is stationary up to deterministic common rotations, the expected increment depends only on the length and is additive and continuous in length. Define its \emph{mean rate} $v(Y)$ in turns by
\[
 \E L_Y(s,t)=(t-s)v(Y).
\]
The rate is additive under multiplication of paths and scales linearly under rescaling of time. For the gap interpolation $U$ of Section~\ref{line}, one has
\begin{equation}\label{countturn}
 |N(s,t]-L_U(s,t)|\le1,\qquad v(U)=\lambda .
\end{equation}
In fact a lift of $U$ in turns is strictly increasing and crosses one integer at each point. The count is the difference of the integer parts of the lift at the two endpoints. Taking expectations and then allowing arbitrarily long intervals proves the rate identity. On each complete or partial gap the slope of this lift belongs to $(\ell,u)$. Hence on every nontrivial interval almost surely
\[
 \ell(t-s)<L_U(s,t)<u(t-s),\qquad s<t .
\]
Taking expectations proves $\ell<\lambda<u$, including strictness.

For the rescaled path $Z$ of \eqref{shift}, \eqref{countturn} gives
\begin{equation}\label{pdrift}
 v(Z)=\frac{\lambda-\omega}{\delta}=p-\frac12 .
\end{equation}
We will also use the two nondecreasing lifts of the paths
\[
 Y_-(t)=\ee^{-2\pi i\ell t}U(t),\qquad
 Y_+(t)=\ee^{2\pi iut}\overline{U(t)}.
\]
Their mean rates are $\lambda-\ell$ and $u-\lambda$. Any nondecreasing lift between two independent uniform phases has expected increment at least $1/2$. Its increment is bounded below by the forward difference modulo one, which is uniform on $[0,1)$. Both paths have uniform marginals and range at most $R+2b$ for a process of range $R$. Sending the lag down to $R+2b$ proves the useful estimate
\begin{equation}\label{naive}
 \epsilon(R+2b)\ge 1/2 .
\end{equation}
For a fixed interval this is effective arbitrarily close to either endpoint. For uniform bounds over all $a,b$, the term $2b$ can be too large. We next use two one-sided observations of the point process.

\subsection{An avoidance estimate}
We first recall the range-intensity restriction from the one-dimensional avoidance theory of Hofer-Temmel \cite{HT,HTline}. In the normalization of \cite[Theorem~4]{HTline} the range is one. We only need an elementary implication and prove it directly.

\begin{lemma}\label{avoid}
If a stationary point process on $\R$ has positive finite intensity $\lambda$, dependence range $R$ and almost surely no gaps longer than a fixed constant, with points unbounded in both directions, then
\[
 \lambda R>1/\ee.
\]
\end{lemma}
\begin{proof}
Suppose first that $R>0$ and $\lambda R\le1/\ee$. Put $V(t)=\PP(N(0,t]=0)$ for $t\ge0$, and $V(t)=1$ for $t<0$. This function is Lipschitz with constant $\lambda$, since the loss in avoidance over an increment is at most the expected number in the new part. For $s>R$ and $h>0$ the event that the empty interval ends in $(t,t+h]$ requires avoidance up to $t-s$ and a hit in $(t,t+h]$. These two tests are independent when $t-s>0$. With the empty test interpreted as automatic otherwise,
\[
 V(t)-V(t+h)\le V(t-s)\lambda h,\qquad t\ge0 .
\]
Let $s\downarrow R$ and differentiate at points of differentiability in $t$. Then $V'(t)\ge-\lambda V(t-R)$ almost everywhere for $t>0$.

Set $W(t)=\ee^{t/R}V(t)$ for all real $t$. For almost every $t>0$,
\[
 W'(t)\ge R^{-1}W(t)-\lambda\ee W(t-R)
 \ge R^{-1}\big(W(t)-W(t-R)\big).
\]
The function $W$ is increasing up to time zero. If it is nondecreasing up to $kR$, then on $[kR,(k+1)R]$ the right side is at least $(W(t)-W(kR))/R$. Multiplying the difference by $\ee^{-t/R}$ shows $W(t)\ge W(kR)$ on this interval and then $W'(t)\ge0$ almost everywhere there. Induction gives $V(t)\ge\ee^{-t/R}$ for all $t\ge0$, contradicting bounded gaps. If $R=0$, use any sufficiently small positive range instead.
\end{proof}

\subsection{Low intensity}
Put $\eta_-=\lambda-1/b$ and $x_-=\eta_- b$. At time $t$ let $A(t)$ be the age of the last point, namely $t-\max(P\cap(-\infty,t])$. It lies in $[0,b)$ and is read from $[t-b,t]$. Its fractional value $A(t)/b$ has a law with density bounded by $\lambda b=1+x_-$ on $[0,1)$. Indeed for Borel $E\subset[0,1)$ the event $A(t)/b\in E$ requires a point in $t-bE$, of expected count $\lambda b|E|$.

The function $A(t)/b-t/b$ is constant between points and at a point terminating a gap of length $g$ jumps by $-g/b$. Add the running point count to make the jumps positive. More precisely, the increment
\[
 J_-(s,t)=N(s,t]+\frac{A(t)-A(s)}b-\frac{t-s}b
\]
is a sum of positive jumps $1-g/b$ and has expectation $\eta_-(t-s)$. When $t-s>R+b$ the two endpoint ages are independent. Conditional on the first, the fractional part of $J_-(s,t)$ has density at most $1+x_-$, by translation modulo one of the second fractional age. A variable on $[0,1)$ with density at most $M$ has expectation at least $1/(2M)$, by integrating $\PP(X>v)\ge1-Mv$ up to $1/M$. Since $J_-$ is nonnegative it dominates its fractional part. Taking the lag down to $R+b$ and using Lemma~\ref{avoid} gives
\begin{equation}\label{lowcost}
 R\eta_-\ge\frac1{2(1+x_-)}-x_-,
 \qquad
 R\eta_->\frac{x_-}{\ee(1+x_-)} .
\end{equation}
For $x_-\le3/10$ the first lower bound is at least $5/13-3/10>1/12$. For $x_-\ge3/10$ the second is at least $3/(13\ee)>1/12$.

\subsection{High intensity}
Set $\eta_+=1/a-\lambda$ and $x_+=a\eta_+$. Here $b$ could be very large. Use the clipped age
\[
 B(t)=\min\{A(t)/a,1\}.
\]
It depends only on $[t-a,t]$. Since an interval of length $a$ contains at most one point, the law of $B(t)$ on $[0,1)$ has constant density $\lambda a=1-x_+$ and the remaining mass $x_+$ is at $1$. Consider
\[
 J_+(s,t)=\frac{t-s}{a}-N(s,t]-B(t)+B(s).
\]
The jumps of $B$ cancel the count, since $B$ falls from one to zero at an arrival. Between arrivals $J_+$ has slope zero or $1/a$, starting at zero. Thus it is nonnegative and its expected value is $\eta_+(t-s)$.

For $t-s>R+a$ the two clipped ages are independent. Their difference modulo one, shifted by $(t-s)/a$ and with the appropriate sign, is a mixture with uniform component of weight $1-x_+^2$, since any pair of components including a uniform one has uniform difference. We conclude that
\begin{equation}\label{highcost}
 R\eta_+\ge\frac{1-x_+^2}{2}-x_+ .
\end{equation}
We also have $R\eta_+\ge x_+$ by the forbidden-distance argument. The two right sides have maximum at least $\sqrt5-2$, their common value at intersection. This completes the lower bound $R\epsilon\ge1/12$ in Theorem~\ref{profileintro}.

\subsection{A comparison of parameter regimes}
With gaps in $(1,2)$ and $\lambda=1-\xi$ for $0<\xi<1/4$, one has $\epsilon=\xi$ and \eqref{highcost} gives
\[
 R\ge\frac{1-\xi^2}{2\xi}-1 .
\]
The forbidden-distance bound alone gives only $R\ge1$. If instead $\lambda=1/2+\xi$, \eqref{lowcost} gives $R\ge1/(2\xi(1+2\xi))-2$. Both leading coefficients are at least $1/2$ in the scale $1/\xi$. The equality of the actual limiting constants, which need not follow from these lower estimates, will come from reversing the direction of the circle paths.

\section{The variational profile}\label{profiles}

Use the two symmetry classes of Definition~\ref{phasedef}. We index them by $i=*$ for the base class and $i=\sym$ when conjugate time reversal is imposed. In each class put
\[
 K_i(p)=\inf\{H:\ \text{there is an admissible path of range }H
                         \text{ with }v(Z)=p-1/2\}.
\]
The free parameter is a mean rate, while the almost sure bound on each signed slope in turns remains $[-1/2,1/2]$. Continuity of expected increments proved in Section~\ref{rates} means that the rate constraint is closed on this compact path space.

\subsection{Time and phase changes}
The interpolant used for Proposition~\ref{upper} has mean rate zero. Complex conjugation of all its independent labels leaves their law unchanged and reverses each signed increment. Thus $K_{\sym}(1/2)\le17$.

Let $p,q\in(0,1)$ and define
\[
 s=\min\left\{\frac{q}{p},\frac{1-q}{1-p}\right\},\qquad
 d=q-\frac12-s\left(p-\frac12\right).
\]
From a path with parameter $p$ form
\begin{equation}\label{driftchange}
 \widetilde Z(t)=\ee^{2\pi i dt}Z(st).
\end{equation}
The signed slopes belong to $[d-s/2,d+s/2]$, a subset of $[-1/2,1/2]$ since $sp\le q$ and $s(1-p)\le1-q$. The new rate is $q-1/2$. Stationarity follows from the stationarity and common rotation invariance of the original path. Both common rotation invariance and conjugate time reversal, when required, persist. The range changes from $H$ to at most $H/s$.

Taking $p=1/2$ proves finiteness at every $q$. By compactness all the infima are attained. Applying \eqref{driftchange} to minimizers and exchanging $p,q$ gives
\begin{align}
 K_i(q)&\le K_i(p)\max\left\{\frac{p}{q},\frac{1-p}{1-q}\right\},
 \label{comparison}\\
 \frac{1}{2\min(p,1-p)}&\le K_i(p)\le\frac{17}{2\min(p,1-p)}.
 \label{profilebounds}
\end{align}
For the lower bound, use the nondecreasing lifts of $\ee^{\pi it}Z(t)$ and $\ee^{\pi it}\overline{Z(t)}$ of rates $p,1-p$. At lags greater than the range their expected increments are at least $1/2$, as for \eqref{naive}.

Equation~\eqref{comparison} gives continuity. For $p<q$ it also gives
\[
 pK_i(p)\le qK_i(q),\qquad (1-q)K_i(q)\le (1-p)K_i(p).
\]
Conjugation takes $p$ to $1-p$ in either symmetry class. It follows that the endpoint limits
\begin{equation}\label{Gamma}
 \Gamma_i=\lim_{p\downarrow0}pK_i(p)
 =\lim_{p\uparrow1}(1-p)K_i(p)
\end{equation}
exist and lie in $[1/2,17/2]$. No admissible finite-range path has mean rate equal to $1/2$ or $-1/2$, by the same independent endpoint argument applied to a nondecreasing lift of mean rate zero. Every free minimizer therefore has parameter in $(0,1)$. This proves the two minimum identities of Theorem~\ref{profileintro}.

\subsection{A construction at exact intensity}
Given $a,b,\lambda$ and $p$ as in \eqref{param}, choose a minimizing path of range $K_i(p)$. A direct slowdown of its random part could change the intensity. To compensate, fix $0<\tau<1$ and set
\begin{equation}\label{carrier}
 \nu=\omega+\tau(\lambda-\omega),\qquad
 Y(t)=\ee^{2\pi i\nu t}Z((1-\tau)\delta t).
\end{equation}
The signed slopes of its lift in turns belong to the closed interval
\begin{equation}\label{strict}
 [\,\ell+\tau(\lambda-\ell),\ u-\tau(u-\lambda)\,]
 \subset(\ell,u).
\end{equation}
In particular the crossings of $1$ in \eqref{carrier} form a stationary point process with strict gaps, of the chosen symmetry and of range at most $K_i(p)/((1-\tau)\delta)$, by the proof for \eqref{cross}. Its intensity is the mean rate of $Y$, since the discrepancy between increments and counts is at most one. This rate is
\[
 \nu+(1-\tau)\delta(p-1/2)
 =\omega+\tau(\lambda-\omega)+(1-\tau)(\lambda-\omega)=\lambda .
\]
Letting $\tau\downarrow0$ proves the finite-parameter bound
\begin{equation}\label{prescribedupper}
 \delta R_i(a,b;\lambda)\le K_i(p).
\end{equation}
Together with \eqref{profilebounds} and Section~\ref{rates} this proves the order assertion in Theorem~\ref{profileintro}.

There is a particularly simple version available without a minimizing path. Use the zero-rate process $Z_0$ of Proposition~\ref{upper} and take the crossings of
\begin{equation}\label{explicitline}
 \ee^{2\pi i\lambda t} Z_0(\xi t),\qquad 0<\xi<2\epsilon .
\end{equation}
Then all signed slopes are in $[\lambda-\xi/2,\lambda+\xi/2]$, the intensity is $\lambda$ and the range is at most $17/\xi$. In particular one can construct such a process from any of the auxiliary weak limits in Proposition~\ref{upper}. Section~\ref{counts} computes the count variance for this construction.

\subsection{Adding positional randomness}
Either construction at a fixed positive slowdown has a deterministic margin in every gap. In the case of \eqref{carrier}, put
\[
 a'=\frac{1}{u-\tau(u-\lambda)},\qquad
 b'=\frac{1}{\ell+\tau(\lambda-\ell)}.
\]
Then $a<a'\le b'<b$ and the gaps belong to $[a',b']$. Choose $h>0$ with $2h<\min(a'-a,b-b')$. Move each point independently by a uniform displacement in $[-h,h]$. The order is preserved, the gaps remain in $(a,b)$, and the range increases by at most $2h$. These marks preserve the required symmetries. The mean count measure is unchanged, by integrating the translation-invariant original mean measure against the displacement law.

The displaced process satisfies \eqref{condlaw} with Lebesgue measure. To see this, condition on the initial points, enumerate the finitely many possible contributors to a bounded window, and fix a proposed subset of them as the inside indices. Freeze all the other displacements. On the event of this choice of inside indices the exterior is fixed. The remaining independent positions have a joint Lebesgue density before restriction to the event. The Poisson expansion and Fubini argument of Theorem~\ref{conditional} now apply. Letting the displacement radius and the slowdown tend to zero preserves the upper bound in \eqref{prescribedupper} for the \emph{infimum} when this absolute continuity is required.

For example, with gaps in $(1,2)$ and intensity $3/4$, take $\xi=1/4$ in \eqref{explicitline}. The slopes are between $5/8$ and $7/8$, giving gaps in $[8/7,8/5]$. Independent displacements of radius $1/20$ preserve the strict inequalities. The resulting process has range at most $68+1/10$ and conditional densities in all bounded windows in the sense of \eqref{condlaw}.

\subsection{Convergence away from the two ends}
Suppose $b_n/a_n\to1$, with $p_n\to p\in(0,1)$ and prescribed intensities $\lambda_n=1/b_n+p_n\delta_n$. Then
\begin{equation}\label{interior}
 \delta_n R_i(a_n,b_n;\lambda_n)\longrightarrow K_i(p).
\end{equation}
The upper bound is \eqref{prescribedupper} and continuity. For the lower bound pass to a subsequence attaining the lower limit and choose processes of the stated intensities with normalized ranges within $1/n$ of the normalized infima. Form $Z_n$ as in \eqref{shift}. The same compactness argument used for \eqref{limit} gives an admissible limiting process of range at most the lower limit. Equation~\eqref{pdrift} and continuity of expected increments give its rate $p-1/2$, proving \eqref{interior}. This argument works uniformly on closed subintervals of $(0,1)$ by subsequence extraction. Near an endpoint the normalized ranges need no longer be bounded and we require a different compactness argument.

\section{Uniform convergence up to the endpoint rates}\label{ends}

There are two difficulties at the ends of the interval. On the time scale giving bounded dependence the deterministic rotation may be very fast. More importantly, the random path itself can have arbitrarily large speed on short subintervals, even though its expected increment stays fixed. We control the latter problem by observing the path only at the points of an independent fine net. Between observations we retain the forward displacement modulo one and discard whole turns.

\subsection{A one-sided variational problem}
Consider continuous circle processes with stationary and common rotation-invariant law, with the optional symmetry indexed by $i$ as before. Require their lifts in turns to be nondecreasing with mean rate one, and to have some deterministic finite Lipschitz bound which may depend on the process. Then
\begin{equation}\label{positiveproblem}
 \Gamma_i=\inf\{\text{dependence ranges in this class}\}.
\end{equation}
Indeed, for a speed bound $1/p$, $0<p<1$, the exact infimum is $pK_i(p)$. The bijective transformation of path laws is
\[
 Y(t)=\ee^{\pi i t/p}Z(t/p),
 \qquad Z(s)=\ee^{-\pi i s}Y(ps).
\]
The forward map adds $1/2$ to the original rate before speeding up time by $1/p$. It takes the slope interval $[-1/2,1/2]$ onto $[0,1/p]$ and multiplies ranges by $p$. Both transformations preserve the required symmetries. All finite speed bounds are included as $p\downarrow0$, proving \eqref{positiveproblem}. We do not assume attainment in this class without a common speed bound.

\begin{lemma}\label{repair}
Let $Y_n$ be continuous circle processes with nondecreasing lifts of mean rate one. Suppose the increment expectations are $t-s$ on $[s,t]$ and
\begin{equation}\label{rapid}
 Y_n(\cdot+h)\ \stackrel{\rm law}{=}\ \ee^{2\pi i f_n h}Y_n(\cdot),
 \qquad |f_n|\longrightarrow\infty .
\end{equation}
Assume conjugate time reversal when $i=\sym$. If $H_n$ are dependence ranges with $H_n\to H<\infty$, then $H\ge\Gamma_i$.
\end{lemma}

\begin{proof}
Fix $d>0$. Independently of $Y_n$ take a stationary reflection-invariant $d$-net on $\R$ with range $C_1d$ from Theorem~\ref{net}, with $C_1$ fixed. Consecutive sample times have distance in $(d,2d]$. Given two consecutive values on the circle, choose the forward increment in $[0,1)$, taking zero when equal. Interpolate with constant slope equal to the increment divided by the interval length. Denote the result by $W_n$.

The operation uses just the two bracketing samples, so $W_n$ has range at most
\[
 \max\{H_n,C_1d\}+4d .
\]
For a deterministic finite list of observation times this follows by reading the joint input in the closed $2d$-neighborhood of the list, using continuity for evaluation at random sample times. Cylinder events suffice for arbitrary lists. The rule commutes with common rotations and translations. It also commutes with conjugate time reversal, since reversing the endpoints and conjugating leaves the forward difference modulo one unchanged. Thus $W_n$ satisfies \eqref{rapid} with the same $f_n$ and has the required additional symmetry when imposed. No continuity of the interpolation rule as a function of pairs of endpoint values is needed.

The new path has nondecreasing lifts of speed at most $1/d$ in turns. Its mean rate $v_n$ is at most one. In fact on each complete sampling interval the retained increment is bounded by the original increment, which is nonnegative and has the same fractional part. Enlarging $[0,T]$ to the neighboring sampling points and using monotonicity at the two ends gives
\[
 L_{W_n}(0,T)\le L_{Y_n}(-2d,T+2d).
\]
Taking expectations gives $Tv_n\le T+4d$, and $T$ is arbitrary.

For fixed $d$ there is now a common speed bound. Extract a weak limit $W$ on that compact path space. Nondecreasing increments pass to the limit by the partition formula of Section~\ref{rates}. For any common rotation through $2\pi v$, use shifts $h_n=v/f_n$ in \eqref{rapid}. Uniform Lipschitz continuity makes their effect tend to the identity on compact time intervals. Hence $W$ has common rotation invariance. For any fixed shift, pass to a further subsequence on which the corresponding rotations converge to conclude stationarity. The range is at most $\max\{H,C_1d\}+4d$ and the mean rate $v$ belongs to $[0,1]$.

In fact $v>0$. A nonnegative increment of mean zero would vanish almost surely, first on all intervals with rational endpoints and then on all intervals by continuity. A constant path with uniform marginal cannot have finite dependence range. The time change $W(t/v)$ therefore gives a process of mean rate one and finite deterministic speed bound $1/(dv)$. Its range is at most
$v(\max\{H,C_1d\}+4d)$. By \eqref{positiveproblem},
\[
 \Gamma_i\le\max\{H,C_1d\}+4d .
\]
Sending $d$ down to zero proves the assertion.
\end{proof}

The possible loss of mean rate when dropping full turns has a favorable sign. Restoring that rate speeds up time and can only reduce the dependence range. This is why the approximation needs neither uniform integrability of peak speeds nor a continuity assertion for a choice of argument across the positive real axis.

\subsection{Approach to an endpoint}
Take parameters with $\min(p_n,1-p_n)\to0$ and $b_n\epsilon_n\to0$. We claim
\begin{equation}\label{edgeanswer}
 \epsilon_n R_i(a_n,b_n;\lambda_n)\longrightarrow\Gamma_i.
\end{equation}
Equation~\eqref{prescribedupper}, the symmetry of $K_i$ and \eqref{Gamma} give the upper bound. For the reverse direction choose a subsequence attaining the lower limit, then choose processes with ranges $R_n$ within $1/(n\epsilon_n)$ of the infima. Pass further so that $p_n\to0$ or $p_n\to1$. Write $U_n$ for the original gap interpolations of mean rate $\lambda_n$.

In the first case put
\[
 Y_n(t)=\exp\left(-\frac{2\pi i t}{b_n\epsilon_n}\right)U_n(t/\epsilon_n).
\]
The lift has nonnegative slopes and mean rate $(\lambda_n-1/b_n)/\epsilon_n=1$. The translation frequency is $-1/(b_n\epsilon_n)$, diverging in absolute value by hypothesis. In the second case take
\[
 Y_n(t)=\exp\left(\frac{2\pi i t}{a_n\epsilon_n}\right)
             \overline{U_n(t/\epsilon_n)} .
\]
Here the mean rate is $(1/a_n-\lambda_n)/\epsilon_n=1$, and the positive translation frequency diverges since $a_n<b_n$. In either case conjugate time reversal is preserved for the symmetric class. Dependence ranges are bounded by $\epsilon_n(R_n+2b_n)$, tending to the lower limit under consideration. Lemma~\ref{repair} proves the reverse bound in \eqref{edgeanswer}.

For fixed $a,b$ and $\lambda$ tending to either endpoint the hypotheses of \eqref{edgeanswer} hold. This proves the last claim of Theorem~\ref{profileintro}. In the narrow-gap regime $b_n/a_n\to1$ we have $b_n\epsilon_n\le b_n\delta_n/2\to0$ without any constraint on the choice of intensities. If \eqref{uniform} failed, take a sequence along which the displayed relative error is bounded below by some positive constant, and pass to a subsequence on which $p_n$ converges in $[0,1]$. At an interior limit, \eqref{interior} and continuity of $K_i$ give a contradiction. At an endpoint write the ratio as
\[
 \frac{\epsilon_n R_i(a_n,b_n;\lambda_n)}
 {\min(p_n,1-p_n)K_i(p_n)} .
\]
Numerator and denominator converge to $\Gamma_i\ge1/2$ by \eqref{edgeanswer} and \eqref{Gamma}. This proves uniform convergence and completes Theorem~\ref{profileintro}.

\begin{corollary}\label{absoluteprofiles}
The limits \eqref{limit}, \eqref{uniform} and \eqref{edgeanswer} and the upper bounds \eqref{prescribedupper} continue to hold if the line process must satisfy \eqref{condlaw} with Lebesgue measure for each bounded Borel window.
\end{corollary}
\begin{proof}
All lower bounds persist on the smaller classes. The upper bounds at prescribed intensity follow from the displacement construction after \eqref{strict}. Thus the ratios in \eqref{uniform} and the limits in \eqref{edgeanswer} are squeezed between the same bounds. For the unconstrained problem use a minimizing parameter $p$ of $K_i$ and prescribe intensity $1/b+p\delta$ for each pair of gap endpoints.
\end{proof}

\subsection{A two-parameter example}
Write $a=1$, $b=1+\zeta$ and prescribe the intensity
$\lambda=1-\zeta^2$ for small $\zeta>0$. Then $\delta=\zeta/(1+\zeta)$ and
\[
 1-p=\frac{\zeta^2}{\delta}=\zeta(1+\zeta).
\]
At free intensity the range is asymptotic to $\rho/\zeta$ in the base class. At the stated intensity the range is asymptotic to $\Gamma_*/\zeta^2$. This uses the endpoint analysis, since the relative position of the prescribed intensity does not remain in a compact subinterval of $(0,1)$.

\section{A strict lower bound on the limiting speed}\label{lower}

We finish Theorem~\ref{range} by proving an obstruction at unit dependence range. A common rotation in a translation identity is allowed to depend deterministically on the translation. This will let us treat the paths in \eqref{shift} directly.

\begin{theorem}\label{speed}
Let $Z$ be a continuous $\T$-valued process of dependence range one, with uniform marginals. Suppose every translation preserves its law up to a common rotation. Its paths cannot be almost surely Lipschitz with angular speed at most $\pi c$, where $c=1.00025$.
\end{theorem}

For a compactly supported correlation, the sharp one-dimensional minimum-curvature inequality goes back to Bohman \cite{Boh} and Papoulis \cite{Pap}, as discussed by Ehm, Gneiting and Richards \cite[p.~4680, after Theorem~5.1]{EGR}. It gives the threshold $\pi$ in this normalization. We include the factorization and estimate near equality. The extra restriction will come from the fact that motion on a circle has just two possible directions at nonzero velocity.

\subsection{A factor with controlled energy}
Suppose the speed bound in Theorem~\ref{speed} holds. Let
\[
 r(t)=\E[Z(t)\overline{Z(0)}].
\]
Common rotations cancel, so the covariance between times $t,u$ is $r(t-u)$. Uniformity and independence give $r(t)=0$ for $|t|>1$, and continuity gives the same at $|t|=1$. Write $T_t f(x)=f(x+t)$ and use the inner product linear in its first argument on $L^2(\R)$.

\begin{lemma}\label{factor}
There is an absolutely continuous complex function $f$, supported on $[0,1]$, with
\[
 r(t)=\langle T_t f,f\rangle,\qquad
 \|f\|_2=1,\qquad \|f'\|_2\le\pi c .
\]
\end{lemma}
\begin{proof}
For each integer $N\ge2$, form the Laurent polynomial
$P(z)=\sum_{|l|<N}r(l/N)z^l$.
On $|z|=1$ it is nonnegative, since it is the limit as $M\to\infty$ of
\[
 \frac1M\E\left|\sum_{j=1}^M z^j Z(j/N)\right|^2 .
\]
Here the coefficient of $z^l$ tends to $r(l/N)$ and only the indicated lags contribute. By the elementary Fej\'er--Riesz argument $P$ is a squared modulus on the circle. Indeed if its actual degree is $k>0$, the roots of $z^kP(z)$ off the circle come in conjugate reciprocal pairs, with no root at zero. Roots on the circle have even multiplicity by nonnegativity. Choosing one from each pair and half of each circle multiplicity gives a degree-$k$ polynomial whose squared modulus, multiplied by $z^k$ on the circle, has the same roots with multiplicity. Adjust the positive constant factor. The constant case is immediate.

Index the resulting coefficients from $1$ to $N$ with zero padding, extending by zero to all integers. Comparing coefficients gives
\[
 \sum_j v_{j+l}\overline{v_j}=r(l/N),\qquad \sum_j |v_j|^2=1 .
\]
In particular
\[
 N^2\sum_j|v_{j+1}-v_j|^2
 =2N^2(1-\operatorname{Re} r(1/N))
 =N^2\E|Z(1/N)-Z(0)|^2\le\pi^2c^2 .
\]
Linearly interpolate $\sqrt N v_j$ at $j/N$. The squared derivative norm is the left side above. The interpolants vanish off $[0,1+1/N]$ and have modulus of continuity at most $\pi c\sqrt{|x-y|}$ by Cauchy--Schwarz. Along a subsequence they converge uniformly on $[0,2]$ and their derivatives converge weakly in $L^2$. Integrating on intervals identifies the weak limit as the derivative of an absolutely continuous $f$ with the required support and energy. The step functions with the same left endpoint values converge to $f$ in $L^2$ by the uniform modulus. Their correlations at lags $l/N$ are exactly $r(l/N)$. Approximate each real lag by these mesh lags and use continuity of translation in $L^2$ to conclude.
\end{proof}

Put $e(x)=\sqrt2\sin(\pi x)$ on $[0,1]$ and zero elsewhere. Adjust the phase so that $f=ue+v$, $u\ge0$, $v\perp e$. By the sine series for functions with zero boundary values,
\[
 \|f'\|_2^2=\pi^2u^2+\|v'\|_2^2,\qquad
 \|v'\|_2^2\ge4\pi^2\|v\|_2^2 .
\]
Indeed the sine coefficients of $v$ multiplied by their frequencies are the cosine coefficients of $v'$ by integration by parts, and the constant coefficient of $v'$ vanishes. Put $d=c^2-1<0.000501$. Since $u^2+\|v\|_2^2=1$, we have
\[
 \pi^2\le\|f'\|_2^2,\qquad
 \|v\|_2^2\le d/3,\qquad \|v'\|_2^2\le4\pi^2d/3 .
\]
Thus, writing $g=e'/\pi$, $w=(f'-e')/\pi$ and using $1-u\le1-u^2$,
\begin{equation}\label{small}
 \|w\|_2\le\sqrt{4d/3+d^2/9}<0.026 .
\end{equation}
The choice $f=e$ realizes the lower energy $\pi^2$ at the level of correlations.

\subsection{Short translations of the derivative}
Take $h=1/30$. For $0\le s\le h$, direct integration of $g=\sqrt2\cos(\pi x)$ on its support gives
\begin{equation}\label{cos}
 \frac{\|(T_s-I)g\|_2^2}{4}
 =\frac{1-(1-s)\cos(\pi s)+\sin(\pi s)/\pi}{2}
 \le s+\frac{\pi^2s^2}{4}\le1.083s .
\end{equation}
To control the cross term with $w$, use its support. On $[s,1-s]$ the quantity $(2I-T_s-T_{-s})g$ is $2(1-\cos(\pi s))g$. On either boundary strip of length $s$ its absolute value is at most $\sqrt2(2-\cos(2\pi s))$, since just one translated term remains and has the sign of $g$. Consequently
\begin{align*}
 \|\1_{[0,1]}(2I-T_s-T_{-s})g\|_2^2
 &\le 4s(2-\cos(2\pi s))^2+\pi^4s^4\\
 &\le 4s(1.024)^2 .
\end{align*}
For the last inequality use $\pi^2<10$ and $(1+20h^2)^2+25h^3<1.024^2$. Moving one difference in the inner product to the other side, the cross term in $\|(T_s-I)(g+w)\|_2^2/4$ is at most half this restricted norm times $\|w\|_2$. With \eqref{small}, \eqref{cos} and $\|(T_s-I)w\|_2\le2\|w\|_2$, this gives
\begin{equation}\label{translation}
 \frac{\|(T_s-I)f'\|_2^2}{4\pi^2}
 \le 1.083s+0.026\cdot1.024\sqrt{s}+0.026^2 .
\end{equation}

\subsection{Velocity signs}
At each fixed time the derivative exists almost surely, by almost everywhere differentiability, Fubini and translation invariance up to rotations. Put
\[
 V(t)=\frac{Z'(t)}{i\pi c}=A(t)Z(t),\qquad
 -1\le A(t)\le1,\qquad \sigma(t)=\operatorname{sign}A(t).
\]
Use zero velocity at exceptional times and take sign $+1$ at zero. These quantities can be chosen jointly measurable using difference quotients. The scalar $A$ is real by tangency and stationary since rotations cancel. Lemma~\ref{factor} identifies the squared mean-square norm of every finite linear combination of values of $Z$ with the squared $L^2$ norm of the same combination of translates of $f$. This passes to derivatives by bounded convergence for $Z$ and convergence of difference quotients in $L^2$ for $f$ (average the translates of $f'$). In particular
\[
 \beta=\E|V(0)|^2=\frac{\|f'\|_2^2}{\pi^2c^2}\ge c^{-2},\qquad
 \frac{\E|V(s)-V(0)|^2}{4}=\frac{\|(T_s-I)f'\|_2^2}{4\pi^2c^2}.
\]

Set $W=\sigma Z$ and $q(s)=\PP(\sigma(s)\ne\sigma(0))$. On a change of sign for $0\le s\le h$,
\[
 1-\operatorname{Re}(W(s)\overline{W(0)})\ge2\cos^2(\pi cs/2).
\]
Elsewhere the left side is nonnegative. Since $V=|A|W$, replacing $W$ by $V$ in the expected product costs at most
$\E[1-|A(s)||A(0)|]\le2(1-\beta)$.
Also $1-\operatorname{Re}\E[V(s)\overline{V(0)}]=1-\beta+\E|V(s)-V(0)|^2/2$.
Hence
\begin{align}
 q(s)&\le\frac{\tfrac32(1-\beta)+\E|V(s)-V(0)|^2/4}{\cos^2(\pi cs/2)}
 \notag\\
 &\le1.003\big(1.083s+0.026\cdot1.024\sqrt s+0.00143\big),\label{sign}
\end{align}
using \eqref{translation}, $1-\beta<0.000501$ and $\cos^2(\pi cs/2)\ge1-(\pi ch/2)^2$. Evaluation and averaging, with $\sqrt h<0.183$, give
\begin{equation}\label{numbers}
 q:=q(h)<0.0426,\qquad Q:=\frac1h\int_0^h q(s)\,ds<0.0229 .
\end{equation}

\subsection{Agreement on a mesh}
Let $J$ count changes of sign between successive samples at $0,h,\ldots,30h=1$. Put $E=\{J=0\}$ and $p=\PP(E)$. The pairs $(Z(0),\sigma(0))$ and $(Z(1),\sigma(1))$ are independent. Indeed, recover the first value and derivative from a sequence of times strictly below zero, and the second from times strictly above one. Each two finite selections from opposite lists are separated by more than one, giving independence of the countable lists. Almost sure differentiability at these two fixed times suffices.

The endpoint signs are independent and identically distributed, so they agree with probability at least $1/2$. Agreement with at least one change requires at least two. Thus
\begin{equation}\label{changes}
 30q=\E J\ge1+\PP(\sigma(0)=\sigma(1))-2p\ge 1.5-2p,
 \qquad p\ge0.75-15q .
\end{equation}
Let $D$ be the angular distance from $Z(1)$ to $-Z(0)$ divided by $\pi$. Independence and uniformity give $D$ uniform on $[0,1]$, whence
\[
 \E[D\1_E]\ge\int_0^p(p-u)\,du=p^2/2
\]
by integrating $\PP(E\cap\{D>u\})$. On $E$ compare the angular integral $\pi c\int_0^1 A(t)\,dt$ to a half-turn in the common mesh direction. Lifting the angle along the path yields
\[
 D\le c-1+c\int_0^1 |A(t)-\sigma(0)|\,dt .
\]
The integrand is bounded by $1-|A(t)|+2\1_{\{\sigma(t)\ne\sigma(0)\}}$. On $E$, a sign different from $\sigma(0)$ at $t=jh+s$, $0\le s\le h$, differs from \emph{both} signs at $jh$ and $(j+1)h$. For three binary signs, the indicator that the middle differs from both endpoints equals half the sum of the two adjacent disagreement indicators minus half the endpoint disagreement indicator. Thus
\[
 2\PP(E,\ \sigma(jh+s)\ne\sigma(0))
 \le q(s)+q(h-s)-q(h).
\]
Integrating over all thirty cells and using $\E|A(t)|\ge\beta$ gives
\[
 \frac{(0.75-15q)^2}{2}
 \le \frac{p^2}{2}\le\E[D\1_E]
 \le c-1+c(1-\beta+2Q-q).
\]
This contradicts \eqref{numbers}. Indeed subtract $c-1+c(0.000501+2\cdot0.0229-q)$ from the left side. The difference has derivative $-15(0.75-15q)+c<0$ on $[0,0.0426]$ and is still positive at $0.0426$. There the left side exceeds $0.0061$ while the quantity subtracted is below $0.004$. This proves Theorem~\ref{speed}.

\subsection{Consequences}
If the minimum in Definition~\ref{phasedef} were at most $c$, then $Z(ct)$ for a minimizing law would contradict Theorem~\ref{speed}. Thus $\rho_{\sym}\ge\rho>c$. Applying the same rescaling to \eqref{shift} forces $\delta(R+2b)>c$. Taking the infimum gives the other lower bound of \eqref{bounds}, completing the proof of Theorem~\ref{range}.

The two minima can also be compared without using the numerical bounds. For independent copies $Z_1,Z_2$ of a minimizer for $\rho$, the product $Z_1(t/2)\overline{Z_2(-t/2)}$ is stationary and rotation invariant. Its angular speed is at most $\pi$ and conjugate time reversal interchanges the copies. Hence $\rho_{\sym}\le2\rho$. Determining either minimum, or whether they coincide, remains open here.

\section{Fluctuations of the counts}\label{counts}

Finite dependence restricts the extent of correlations. It does not by itself force large fluctuations. For example, successive differences of independent identically distributed bounded variables form a stationary $1$-dependent sequence with bounded partial-sum variances. Counts on the line have an extra arithmetic property. Their means on intervals can be made exactly half an odd integer by varying the interval length, while the counts themselves remain integral.

We use this property to bound the asymptotic variance away from zero quantitatively. Janson \cite[Theorem~1.1]{Jan} characterizes degeneracy for stationary finitely dependent sums in terms of representations as successive differences. The estimate below uses two conditional expectations to quantify an obstruction to such a representation. The central limit step is a bounded case of the classical limit theorem for $m$-dependent variables, for which see also \cite{JanCLT}.

\begin{theorem}\label{variance}
Let $P$ be stationary on the line with gaps in $(a,b)$, intensity $\lambda$ and dependence range $R$. Assume as before that it is almost surely unbounded in both directions. The limit
\[
 v_P=\lim_{T\to\infty}\frac{\operatorname{Var} N(0,T]}{T}
\]
exists and satisfies
\begin{equation}\label{varbounds}
 \frac{1}{100\pi^4(4\delta R+1)^2 R}
 \ \le\ v_P\ \le\ \frac{3(4\delta R+1)^2}{R}.
\end{equation}
Moreover, as $T\to\infty$,
\[
 \frac{N(0,T]-\lambda T}{\sqrt{T}}\ \Longrightarrow\
 \mathcal N(0,v_P).
\]
\end{theorem}

For a family with $R\le A/\delta$ for a fixed $A$, \eqref{bounds} gives $R\ge1/(2\delta)$. The theorem therefore bounds $v_P$ above and below by positive constant multiples of $\delta$, depending only on $A$. In particular, with gaps in $(1,1+\zeta)$ and range bounded by $A(1+\zeta)/\zeta$, the count variance per unit length has order $\zeta$ as $\zeta\downarrow0$. These comparisons concern the asymptotic variances for the individual laws. They require no uniform convergence rate in $T$.

\subsection{A quantitative estimate for half-integers}
Let $(X_j)_{j\in\Z}$ be a stationary centered square-integrable real sequence which is $1$-dependent on the integer line. Write
\[
 w=\E X_0^2,\qquad r=\E X_0X_1,\qquad s^2=w+2r .
\]
The variance of a sum of $n$ consecutive terms is $nw+2(n-1)r=ns^2-2r$. Thus $s^2\ge0$ and we take $s\ge0$.

\begin{lemma}\label{half}
If $X_0\in\Z+1/2$ almost surely, then
\[
 s^2\ge\frac{1}{25\pi^4 w}.
\]
\end{lemma}
\begin{proof}
Use the past and future sigma fields $\mathcal F_j=\sigma(X_k:k\le j)$ and $\mathcal G_j=\sigma(X_k:k\ge j)$. Define
\[
 U_j=\E[X_{j+1}\mid\mathcal F_j],\qquad
 V_j=\E[X_{j-1}\mid\mathcal G_j].
\]
The joint law of these quantities is stationary, for instance by working on the canonical sequence space and translating the conditional expectations at zero. By $1$-dependence,
$\E[U_j\mid\mathcal F_{j-1}]=0$ and $\E[V_j\mid\mathcal G_{j+1}]=0$. Thus consecutive $U$'s are orthogonal and the same holds for consecutive $V$'s.

Consider
\[
 D_j=X_j+U_j-U_{j-1},\qquad
 D'_j=X_j+V_j-V_{j+1}.
\]
These have conditional expectation zero given $\mathcal F_{j-1}$ and $\mathcal G_{j+1}$ respectively. Direct expansion gives
\begin{equation}\label{D}
 \|D_j\|_2^2=\|D'_j\|_2^2=s^2.
\end{equation}
Indeed $\E X_jU_{j-1}=\|U_{j-1}\|_2^2$, $\E X_jU_j=r$, and the two $U$ norms agree. The corresponding identities for $V$ follow by reversing the indices. By the triangle inequality and orthogonality,
\[
 \sqrt w\le \sqrt2\|U_0\|_2+s,\qquad
 \sqrt w\le \sqrt2\|V_0\|_2+s .
\]

The random variables $U_{-1}$ and $V_1$ are independent, being measurable on opposite sides of the missing index zero. Both are projections of $X_0$ onto their respective sigma fields. Since they are centered,
\[
 q:=\|X_0-U_{-1}-V_1\|_2^2
 =w-\|U_0\|_2^2-\|V_0\|_2^2
 \le 2s\sqrt w .
\]
For $s\le\sqrt w$ the last inequality follows by subtracting $(\sqrt w-s)^2$ from $w$. For $s>\sqrt w$ it follows from $q\le w$.

We now use the half-integer constraint twice. First, $\ee^{2\pi i X_0}=-1$. The identity $D_0=X_0+U_0-U_{-1}$ gives
\[
 \left|\ee^{2\pi i U_0}+\ee^{2\pi i U_{-1}}\right|
 =\left|\ee^{2\pi i D_0}-1\right|\le 2\pi |D_0|.
\]
Take expectations and use stationarity and \eqref{D} to obtain
$|\E\ee^{2\pi i U_0}|\le\pi s$. The reverse decomposition gives $|\E\ee^{2\pi i V_0}|\le\pi s$.
Second, $\cos x\ge1-x^2/2$ gives
\begin{align*}
 1-2\pi^2 q
 &\le \E\cos\big(2\pi(X_0-U_{-1}-V_1)\big)\\
 &\le\left|\E\ee^{2\pi i(U_{-1}+V_1)}\right|
 =\left|\E\ee^{2\pi iU_{-1}}\right|
  \left|\E\ee^{2\pi iV_1}\right|
 \le\pi^2s^2 .
\end{align*}
Thus $1\le\pi^2(s^2+4s\sqrt w)$. If $s\le\sqrt w$, this implies $1\le5\pi^2s\sqrt w$. Otherwise $s\sqrt w\ge w\ge1/4$, so the same bound holds. Squaring proves the lemma.
\end{proof}

\subsection{Blocking the point process}
Choose the smallest $L>R$ with $\lambda L\in\Z+1/2$. It exists, and by Lemma~\ref{avoid}
\begin{equation}\label{Lblock}
 R<L\le R+1/\lambda<(1+\ee)R<4R .
\end{equation}
Set $X_j=N(jL,(j+1)L]-\lambda L$. This is a stationary centered half-integer sequence. A pair of sets of indices at distance at least two gives sets of intervals at distance at least $L>R$ on the line. Hence the sequence is $1$-dependent. By \eqref{countturn} and the bounds on the slopes of the gap interpolation,
\[
 |X_j|\le\delta L+1,\qquad w\le(\delta L+1)^2.
\]
The variance formula preceding Lemma~\ref{half} yields $v_P=s^2/L$ along multiples of $L$. For general $T$ the remaining interval has length less than $L$ and its count is bounded by $L/a+1$. By Cauchy--Schwarz the change in variance relative to the preceding multiple is $O(\sqrt T+1)$ for the fixed law, proving existence of the same limit. Insert the lower bound of Lemma~\ref{half} and the upper bound $s^2\le3w$ into $v_P=s^2/L$ and use \eqref{Lblock} to obtain \eqref{varbounds}.

For completeness we give the blocking argument for the limit law. Put $k=\lfloor n^{1/3}\rfloor$. From the first $n$ variables retain blocks of $k$ consecutive terms, dropping a single term between adjacent blocks and dropping any final incomplete block. The retained block sums are jointly independent, since each block is separated from the union of the others. At most $O(n/k+k)$ terms are dropped. The variance of the sum over any $d$ chosen indices is at most $3wd$, by $1$-dependence and Cauchy--Schwarz. Thus the discarded sum divided by $\sqrt n$ tends to zero in $L^2$.

Let $B_j$ denote the centered sums of the retained blocks. Their total variance divided by $n$ tends to $s^2$ by the exact block variance formula, and
$\max_j |B_j|/\sqrt n\le k(\delta L+1)/\sqrt n\to0$. For each fixed real $t$ the characteristic function of a normalized block has expansion
\[
 \E\exp(it B_j/\sqrt n)
 =1-\frac{t^2\E B_j^2}{2n}+r_{n,j},\qquad
 |r_{n,j}|\le\frac{|t|^3 k(\delta L+1)}{6\sqrt n}\frac{\E B_j^2}{n}.
\]
The errors sum to $o(1)$, the largest absolute deviation from one tends to zero, and the sum of the absolute deviations is bounded. Taking the product therefore gives the limit $\exp(-t^2s^2/2)$, by the expansion of the logarithm at one. The continuity theorem for characteristic functions proves the normal limit for the retained sum, and the discarded sum is negligible. Taking $n=\lfloor T/L\rfloor$ and accounting for the last bounded interval gives the stated limit with variance $s^2/L$. This completes Theorem~\ref{variance}.

\subsection{An exactly computable family}
For the auxiliary point set in Proposition~\ref{upper} denote its intensity by $\kappa$. The gaps in $[1,4]$ give $1/4\le\kappa\le1$ by counting over long intervals. The value may depend on the choice of weak limit. For the process \eqref{explicitline} we have the exact relation
\begin{equation}\label{exactvariance}
 v_P=\frac{\xi\kappa}{12}.
\end{equation}
To prove it, condition on the entire auxiliary point set. Across each consecutive gap the increment in turns of $Z_0$ is the signed shorter difference of two independent uniform labels. The increments on any finite list of consecutive gaps are independent and uniform on $(-1/2,1/2]$. Indeed, reveal the labels in order. Given all previous labels, the next difference is uniform and independent of the previous differences. This also proves independence for arbitrary finite sublists by filling in intermediate gaps.

Let $M$ be the number of complete auxiliary gaps in $[0,\xi T]$. The sum over those gaps has conditional mean zero and variance $M/12$. Its unconditional variance is $\E M/12$, and $\E M=\kappa\xi T+O(1)$ by counting endpoints. At most two partial gaps contribute a bounded additional increment. The discrepancy between the point count of \eqref{explicitline} and the lifted increment of its defining path is at most one. The deterministic carrier contributes $\lambda T$, so Cauchy--Schwarz as before shows that the asymptotic variance is unchanged by these bounded errors. This proves \eqref{exactvariance}. Bounded independent displacements preserving separation also leave the coefficient unchanged, since only a bounded number of points near the two endpoints can change membership in the counting interval.

Thus one can make the variance per unit length arbitrarily small at fixed $a,b,\lambda$ by decreasing $\xi$. The construction pays for this reduction by increasing its range bound to $17/\xi$. In the regime of a bounded product $\delta R$, Theorem~\ref{variance} shows why the variance cannot be made arbitrarily small compared with $\delta$.

\subsection{Positions of successive points}
An observer at zero can also record the locations $T_n$ of the successive points strictly to the right. This is observation from a deterministic location, without conditioning on a point at the origin. The count bounds yield a corresponding limit for the locations.

\begin{corollary}\label{positions}
Under the hypotheses of Theorem~\ref{variance},
\[
 \frac{T_n-n/\lambda}{\sqrt n}\ \Longrightarrow\
 \mathcal N\left(0,\frac{v_P}{\lambda^3}\right),
 \qquad
 \lim_{n\to\infty}\frac{\operatorname{Var}T_n}{n}
 =\frac{v_P}{\lambda^3}.
\]
\end{corollary}
\begin{proof}
For fixed real $x$ put $t_n=n/\lambda+x\sqrt n$. For large $n$, $t_n>0$ and $T_n\le t_n$ exactly when $N(0,t_n]\ge n$. The standardized threshold for the latter event satisfies
\[
 \frac{n-\lambda t_n}{\sqrt{t_n}}\longrightarrow -\lambda^{3/2}x.
\]
The count limit and continuity of the normal law give the asserted convergence in distribution.

To justify the variance limit we bound the tails. With $L$ as in \eqref{Lblock}, separate the complete blocks in $(0,t]$ into even and odd indices. The centered counts within each group are independent and bounded by $\delta L+1$. For $k$ independent centered variables bounded by $M$ in absolute value, the fourth moment of the sum is at most $(k+6\binom{k}{2})M^4$, since any product with an index occurring just once has expectation zero. Adding the two groups and the bounded remainder, using $(|a|+|b|+|c|)^4\le27(a^4+b^4+c^4)$, gives
\[
 \E|N(0,t]-\lambda t|^4\le C(1+t)^2\quad(t\ge0)
\]
for a finite constant depending on the process parameters.

For $x\ge1$ test the two times $n/\lambda\pm x\sqrt n$. An upper-tail event is impossible if its testing time is at least $nb$, since $T_n\le nb$. A lower-tail event is impossible if its testing time is nonpositive. Otherwise the time belongs to $(0,nb]$ and the corresponding count deviates from its mean by at least $\lambda x\sqrt n$. Markov's inequality therefore bounds the probability of $|T_n-n/\lambda|>x\sqrt n$ by $C'/x^4$ uniformly in $n$. This makes the squares of the normalized locations uniformly integrable. The first and second moments converge to those of the displayed normal law, proving the variance limit.
\end{proof}


\clearpage
\begin{thebibliography}{99}

\bibitem{BEG}
L. Barenboim, M. Elkin and U. Goldenberg,
Locally-iterative distributed $(\Delta+1)$-coloring below Szegedy--Vishwanathan barrier, and applications to self-stabilization and to restricted-bandwidth models,
\emph{Proc. ACM Symposium on Principles of Distributed Computing} (2018), 437--446.
\doi{10.1145/3212734.3212769}.

\bibitem{Boh}
H. Bohman,
Approximate Fourier analysis of distribution functions,
\emph{Ark. Mat.} \textbf{4} (1961), 99--157.
\doi{10.1007/BF02592003}.

\bibitem{CT}
N. Chandgotia and A. Thorat,
Finitely dependent processes on subshifts, with an appendix by J. Greb\'ik, F. Ku\v cer\'ak and A. Thorat,
preprint (2026). \arx{2605.02226v2}.

\bibitem{EGR}
W. Ehm, T. Gneiting and D. Richards,
Convolution roots of radial positive definite functions with compact support,
\emph{Trans. Amer. Math. Soc.} \textbf{356} (2004), 4655--4685.
\doi{10.1090/S0002-9947-04-03502-0}.

\bibitem{Folland}
G. B. Folland,
\emph{A Course in Abstract Harmonic Analysis}, 2nd ed.,
CRC Press, 2015. ISBN 978-1-4987-2713-6.

\bibitem{Hol}
A. E. Holroyd,
Symmetrization for finitely dependent colouring,
\emph{Electron. Commun. Probab.} \textbf{29} (2024), 1--12.
\doi{10.1214/24-ECP600}. See also \arx{2305.13980}, p.~13.

\bibitem{HL}
A. E. Holroyd and T. M. Liggett,
Finitely dependent coloring, \emph{Forum Math. Pi} \textbf{4} (2016), e9.
\doi{10.1017/fmp.2016.7}. See also \arx{1403.2448}.

\bibitem{HSW}
A. E. Holroyd, O. Schramm and D. B. Wilson,
Finitary coloring,
\emph{Ann. Probab.} \textbf{45} (2017), 2867--2898.
\doi{10.1214/16-AOP1127}.


\bibitem{HT}
C. Hofer-Temmel,
Shearer's point process, the hard-sphere model, and a continuum Lov\'asz local lemma,
\emph{Adv. Appl. Probab.} \textbf{49} (2017), 1--23.
\doi{10.1017/apr.2016.76}.

\bibitem{HTline}
C. Hofer-Temmel,
Shearer's point process and the hard-sphere model in one dimension,
preprint (2015). \arx{1504.02672}.

\bibitem{HK}
T. Hyt\"onen and A. Kairema,
Systems of dyadic cubes in a doubling metric space,
\emph{Colloq. Math.} \textbf{126} (2012), 1--33.
\doi{10.4064/cm126-1-1}. See also \arx{1012.1985}.

\bibitem{HM}
T. Hyt\"onen and H. Martikainen,
Non-homogeneous $Tb$ theorem and random dyadic cubes on metric measure spaces,
\emph{J. Geom. Anal.} \textbf{22} (2012), 1071--1107.
\doi{10.1007/s12220-011-9230-z}.

\bibitem{Jan}
S. Janson,
On degenerate sums of $m$-dependent variables,
\emph{J. Appl. Probab.} \textbf{52} (2015), 1146--1155.
\doi{10.1017/S0021900200113130}. See also \arx{1312.1563}.

\bibitem{JanCLT}
S. Janson, A central limit theorem for $m$-dependent variables,
preprint (2021). \arx{2108.12263}.

\bibitem{LP}
G. Last and M. Penrose,
\emph{Lectures on the Poisson Process}, Cambridge University Press, 2017.
\doi{10.1017/9781316104477}.

\bibitem{Lin}
N. Linial, Locality in distributed graph algorithms,
\emph{SIAM J. Comput.} \textbf{21} (1992), 193--201.
\doi{10.1137/0221015}.

\bibitem{Pap}
A. Papoulis, Minimum-bias windows for high-resolution spectral estimates,
\emph{IEEE Trans. Inform. Theory} \textbf{19} (1973), 9--12.
\doi{10.1109/TIT.1973.1054956}.

\bibitem{Tim}
\'A. Tim\'ar, Finitely dependent random colorings of bounded degree graphs,
\emph{Ann. Inst. Henri Poincar\'e Probab. Stat.} \textbf{62} (2026), 747--750.
\doi{10.1214/26-AIHP1653}.

\end{thebibliography}
\end{document}